\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Maximum Coherence Length of Piecewise-Rigid Half-Integer Zeta Zero Lattices: Breaking the Positive-Moment and Branching-Random-Walk Walls via Ballot--Bessel Decomposition},
  pdfauthor={Yizhe Sun},
  pdfsubject={Analytic Number Theory, Probability, Riemann Zeta Function, Lean 4 Formal Verification}
]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\RePart}{\mathrm{Re}\,}
\newcommand{\ImPart}{\mathrm{Im}\,}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\ACUE}{\widetilde{\mathrm{ACUE}}}

\makeatletter
\g@addto@macro\@setauthors{\vspace{-0.55em}\begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}\vspace{-0.55em}}
\makeatother

\title[Coherence Length of Piecewise-Rigid Zeta Zero Lattices]{Maximum Coherence Length of Piecewise-Rigid Half-Integer Zeta Zero Lattices: Breaking the Positive-Moment and Branching-Random-Walk Walls via Ballot--Bessel Decomposition}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 15, 2026}

\subjclass[2020]{Primary 11M26; Secondary 11M06, 60J65, 60G50, 68V20}
\keywords{Riemann zeta function, Alternative Hypothesis, log-correlated Gaussian fields, branching random walk, Williams 3D Bessel decomposition, Khas'minskii lemma, Lean 4}

\begin{document}

\begin{abstract}
Under the Riemann Hypothesis (RH), Montgomery's pair correlation theorem constrains normalized spacings of zeros of $\zeta(s)$ only on bounded Fourier support, leaving open rigid half-integer spacings (the Alternative Hypothesis) and slowly drifting lattices studied by Baluyot. Beyond globally rigid and smoothly drifting lattices constrained under RH alone, a natural question arises: what is the maximum coherence length $\Delta_M$ over which piecewise-rigid spacings $\frac{1}{2}\Z + \theta_j$ can persist when phases jump discontinuously at block endpoints chosen adaptively knowing all zeros? Because an adaptive adversary places resets where $|\zeta(\frac{1}{2}+\ii t)|$ is anomalously small, bounding reset errors becomes an extreme-value problem for $-\log|\zeta(\frac{1}{2}+\ii t)|$.

Writing $L_k = \log_k T_0$, we prove three results. First, under RH alone (no spacing or simplicity hypotheses), we close the adaptive $[0,\frac{1}{2}]$ cut Laplace obstruction and bounded-displacement safe-cut reduction down to every $\Delta_M \ge \exp(c\sqrt{L_2 L_3})$ ($c > \sqrt{2}$), via Ballot, Williams 3D Bessel, Khas'minskii, and Girsanov decompositions with Gaussian comparison and Calder\'on--Zygmund excision. Second, we prove unconditionally that $1$-scale and $k$-scale positive-moment bounds are sharply locked at $c = 2\sqrt{2}$ and branching-random-walk geodesics stall at $c = 2$. Third, pairing multi-shell Tao--Ter\"av\"ainen covariance with $\omega$-projections gives unit-circle diagonal annihilation on sparse defects, a mesoscopic valley seal, a fixed-grid upgrade down to $\Delta_M \gg L_2^{-1}$, and a Laplace-cancelled $\exp(C\sqrt{L_2})$ bound (disclosing the hard-gap hypothesis where required).
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

\subsection{From Montgomery's Pair Correlation and the Alternative Hypothesis to Adaptive Phase Resets}
\label{subsec:ah-motivation}

Assume the Riemann Hypothesis (RH), so that every nontrivial zero of the Riemann zeta function $\zeta(s)$ has the form $\rho = \frac{1}{2} + \ii\gamma$ with $\gamma \in \R$. On a dyadic interval $[T_0, 2T_0]$, the mean spacing between consecutive zero ordinates is
\[
  \alpha_0(T_0) := \frac{2\pi}{L_T}, \qquad L_T := \log\frac{T_0}{2\pi},
\]
and we write $L_2 := \log\log T_0$, $L_3 := \log L_2$, and $L_4 := \log L_3$ throughout. In his foundational work~\cite{Montgomery1973}, Montgomery evaluated the pair correlation sum of normalized zero differences $(\gamma - \gamma')/\alpha_0(T_0)$ against test functions whose Fourier transform is supported in $[-1, 1]$. Because this Fourier support is band-limited, Montgomery's theorem is consistent not only with the GUE random-matrix prediction, but also with the \emph{Alternative Hypothesis} (AH), which posits that normalized differences between nontrivial zeros lie asymptotically in the half-integer lattice $\frac{1}{2}\Z$ (see Farmer--Gonek--Lee~\cite{FarmerGonekLee2014} and the comprehensive recent treatment by Baluyot--Goldston--Suriajaya--Turnage-Butterbaugh~\cite{BGSTB2024,BGSTB2025}).

To probe the flexibility of half-integer spacing models compatible with Montgomery's band-limited theorem, Baluyot~\cite{Baluyot2016} introduced \emph{slowly drifting} half-integer lattices in which the unfolded zero counting function obeys $\bar{N}(\gamma_n) \equiv \theta(\gamma_n) \pmod{\frac{1}{2}}$ for a slowly varying phase function $\theta(t)$. In the companion preprint~\cite{Sun2026RigidSmoothAH}, globally rigid zero-hard-gap AH lattices are refuted under RH alone \emph{Chowla-free} (via Mirsky squarefree parity against a narrow-band Toeplitz UV ceiling), while smoothly drifting and Gevrey lattices (together with non-isolated high-density zero clumps) are controlled via perforated-box and strip shell-energy closures pairing Cauchy--Pompeiu boundary identities against unconditional Tao--Ter\"av\"ainen shell covariance.

Moving beyond rigid and smoothly drifting half-integer zero lattices, a sharp quantitative question immediately presents itself:
\begin{quote}
\itshape
How long can local half-integer spacing $\frac{1}{2}\Z + \theta_j$ persist on an interval before the zeros of $\zeta(s)$ are forced to break phase, if the phase $\theta_j$ is allowed to jump discontinuously at block endpoints---even when an adversary chooses the jump locations \emph{adaptively} with full knowledge of all zeros?
\end{quote}
More precisely, partition $[T_0, 2T_0]$ into blocks $[t_b, t_{b+1})$ of minimum length $\Delta_M = \min_{b_1 \neq b_2}|t_{b_1} - t_{b_2}|$, and allow an arbitrary constant phase $\theta_b \in [-\frac{1}{4}, \frac{1}{4}]$ on each block, jumping discontinuously across each cut $t_b$. We ask for the smallest \emph{maximum coherence length} $\Delta_M(T_0)$ above which such piecewise-rigid half-integer zero realizations can be refuted under RH.

\subsection{The Bridge to Log-Correlated Extreme Values of \texorpdfstring{$\zeta(s)$}{zeta(s)} and Branching Random Walks}
\label{subsec:log-corr-bridge}

The passage from smoothly drifting phases to adaptive discontinuous phase resets transforms a classical analytic number theory question into an extreme-value problem for log-correlated fields of the type studied by Harper~\cite{Harper2013}, Arguin--Belius--Harper~\cite{ArguinBeliusHarper2017}, and Arguin--Belius--Bourgade--Radziwi\l\l--Soundararajan~\cite{ABBRS2019}. When a contour integral of a dyadic M\"obius shell Dirichlet polynomial against $\zeta(s)^{-1}$ is shifted across block boundaries $t_b \in B \subset [T_0, 2T_0]$, each discontinuous jump in $\theta_b$ produces a horizontal cut error bounded by the $\omega_R$-damped cut Laplace integral
\begin{equation}
  \label{eq:cut-laplace-def}
  \mathcal{L}_\eta(\omega_R; t)
  := \int_{\eta}^{1/2} \ee^{-\omega_R \alpha / 2}\,
     \bigl\lvert \zeta\bigl(\tfrac{1}{2} + \alpha + \ii t\bigr) \bigr\rvert^{-1}\,\dd\alpha,
\end{equation}
evaluated at $\eta = 0$ (the full cut all the way down to the critical line $\RePart s = \frac{1}{2}$).

If the cut locations $t_b$ lie on a \emph{fixed} grid independent of $\zeta(s)$, averaging over the grid offset $t_0 \in [0, \Delta_M]$ spreads the cut energy uniformly across $[T_0, 2T_0]$ and reduces the coherence threshold all the way to $\Delta_M \gg L_2^{-1}$ (Theorem~\ref{thm:stackr}(3)). By contrast, an \emph{adaptive} adversary knowing all zeros of $\zeta(s)$ can place every cut $t_b \in B$ at the rarest ordinates in $[T_0, 2T_0]$ where $|\zeta(\frac{1}{2} + \alpha + \ii t_b)|$ is anomalously small across logarithmic scales $\alpha = \ee^{-s}$ ($s \in [0, L_2]$). Writing $X_s(t) := -\log|\zeta(\frac{1}{2} + \ee^{-s} + \ii t)|$, the change of variables $\alpha = \ee^{-s}$ converts~\eqref{eq:cut-laplace-def} into the exponential functional $\int_0^{L_2} \ee^{X_s(t_b) - s}\,\dd s$ of a log-correlated field with variance $\approx \frac{1}{2} s$ at scale $s$.

In the companion preprint~\cite{Sun2026HardGap}, assuming a local $\delta$-Hard-Gap zero-spacing hypothesis, a first adaptive obstruction was obtained at $\Delta_M \gg \exp(4\sqrt{L_2 L_3})$. One might hope to sharpen the exponent $4$ simply by optimizing H\"older's inequality over sharp $1$-scale and $k$-scale positive-moment bounds of Soundararajan~\cite{Soundararajan2009} and Harper~\cite{Harper2013}. Our second main result (Theorem~\ref{thm:barriers}) proves that this strategy hits two rigid, unconditional walls:
\begin{enumerate}[label=(\alph*)]
  \item \textbf{The $2\sqrt{2}$ Positive-Moment Lock:} We construct an explicit truncated comonotonic rearrangement field that satisfies \emph{all} $1$-scale $L^{2p}$ and \emph{all} $k$-scale Harper vertical positive-moment bounds simultaneously, yet its adaptive cut energy diverges to $+\infty$ for every $0 < c < 2\sqrt{2}$ (and vanishes at $c = 2\sqrt{2}$). Thus no purely positive-moment inequality can break past $\exp(2\sqrt{2}\sqrt{L_2 L_3})$.
  \item \textbf{The Branching-Random-Walk Geodesic Wall $2$:} Even after accounting for multiscale tree correlations, the noiseless branching-random-walk geodesic profile attains energy scaling $L_2^{1 - c^2/4} / \log L_2$, diverging for every $0 < c < 2$ and vanishing for every $c > 2$.
\end{enumerate}

To break past \emph{both} $2\sqrt{2}$ and $2$ down to $\sqrt{2}$, one must control the \emph{entire path} $s \mapsto X_s(t) - s$ conditioned on reaching its maximum $M_b \in [y, y+1)$ at a first-hitting scale $k_*$: before $k_*$, the path behaves like a 3D Bessel bridge (Williams~\cite{Williams1974}), while after $k_*$ it stays below the barrier $M_b + 1$ with exponentially decaying occupation time in every strip $[-m, 1]$ (Khas'minskii~\cite{Khasminskii1959}) and last-exit drift cancelled by Girsanov's change of measure~\cite{Girsanov1960}. This forces the effective integral width $W_b = L_b / \ee^{M_b}$ to remain $O(1)$ in $L^2$ rather than $O(L_2 / y)$ as on the geodesic, shaving the critical exponent cleanly from $4 \to 2\sqrt{2} \to 2 \to \sqrt{2}$---and doing so under \emph{RH alone}, with zero spacing or simplicity assumptions, by combining Calder\'on--Zygmund high-density box excision with a bounded-displacement safe-cut reduction.

\subsection{Statements of the Main Theorems}
\label{subsec:main-theorems}

All three main theorems below are formalized end-to-end in Lean~4 directly from Mathlib primitives (see Section~\ref{sec:verification} and the repository \url{https://github.com/syz51/rh-omniscient-block-phase-ballot-bessel}). For any $T_1 < T_2$, write
\[
  \mathcal{Z}(T_1, T_2) := \{\rho \in \C : \zeta(\rho) = 0,\; 0 < \RePart\rho < 1,\; T_1 < \ImPart\rho \le T_2\},
\]
and let $m(\rho) \in \N$ denote the multiplicity (analytic order) of $\zeta$ at $\rho$. For $T_0 > 2\pi$ and $a < b$, denote the unfolded interval width by $W_{T_0}(a,b) := (b-a)/\alpha_0(T_0)$, set the top-sliver density threshold
\[
  M_0(T_0) := L_3(T_0)^{1/5},
\]
and write
\[
  \mu_{T_0}(a,b) := \sum_{\substack{\rho \in \mathcal{Z}(-3T_0, 6T_0) \\ a < \ImPart\rho < b}} m(\rho)
\]
for the multiplicity-weighted zero count in the open interval $(a,b)$ inside $(-3T_0, 6T_0]$.

We also define the two comparison barrier energies appearing in Theorem~\ref{thm:barriers} and Theorem~\ref{thm:ballot-sqrt2}(3). For $L_2, u > 0$, set the comonotonic rearrangement profile
\begin{equation}
  \label{eq:comon-def}
  y^*(v, s) := \sqrt{s^2 + s\max\!\bigl(0,\, v - \tfrac{1}{2}\log(s+1)\bigr)} - s,
  \qquad R(L_2, u) := \frac{8 L_2^2}{u^2},
\end{equation}
its truncated field
\[
  F_{\mathrm{com}}(L_2, u; v, s) :=
  \begin{cases}
    y^*(v, s) & \text{if } s \in [L_2 - R(L_2, u), L_2] \text{ and } v \in [u, u + 10 L_2/u], \\
    0 & \text{otherwise,}
  \end{cases}
\]
and its windowed cut energy
\begin{equation}
  \label{eq:comon-energy-def}
  \mathcal{E}_{\mathrm{com}}(L_2, u)
  := \int_u^{u + 10 L_2 / u} \ee^{-v}
     \left(\int_{L_2 - R(L_2, u)}^{L_2} \ee^{F_{\mathrm{com}}(L_2, u; v, s)}\,\dd s\right)^2 \dd v.
\end{equation}
Similarly, define the branching-random-walk geodesic peak height $y_{\mathrm{geo}}(L_2, u) := \sqrt{L_2^2 + L_2 u} - L_2$ (the positive root of $2y + y^2/L_2 = u$) and the geodesic cut energy
\begin{equation}
  \label{eq:brw-geo-def}
  \mathcal{E}_{\mathrm{geo}}(L_2, u)
  := \ee^{-u} \left(\int_0^{L_2} \ee^{(y_{\mathrm{geo}}(L_2, u) / L_2) s}\,\dd s\right)^2.
\end{equation}

\begin{theorem}[Zero-Hard-Gap Full-to-Zero Cut Obstruction Down to $\sqrt{2}$]
\label{thm:ballot-sqrt2}
Assume the Riemann Hypothesis (with no zero-spacing or simplicity hypotheses). Let $c > \sqrt{2}$ and $\varepsilon > 0$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Full-to-zero $[0, \frac{1}{2}]$ cut Laplace closure and safe-cut reduction for arbitrary cuts.}
  There exist $C_{\mathrm{CCM}} > 0$ and $T_\varepsilon \ge \exp(\exp(\exp 3))$ such that for every $T_0 \ge T_\varepsilon$, letting $M_0 := M_0(T_0) = L_3(T_0)^{1/5}$, there exist a finite pairwise-separated list of closed intervals (high-density boxes) $\mathcal{B} = \{[a_j, b_j]\}$ with $b_j < a_{j+1}$ and a map $\mathrm{safeCut} : \R \to \R$ satisfying:
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item \emph{Calder\'on--Zygmund covering, density floor, bounded local density outside $\mathcal{B}$, and physical width cap:} Every interval $(a, b)$ with $b - a \ge \alpha_0(T_0)$ and $\mu_{T_0}(a, b) > M_0 W_{T_0}(a, b)$ is contained in $\bigcup_{I \in \mathcal{B}} (I_1, I_2)$; every $I \in \mathcal{B}$ obeys $\mu_{T_0}(I_1, I_2) / W_{T_0}(I_1, I_2) \ge M_0/6$ and $I_2 - I_1 < 1$; every interval $(a, b)$ of length $\ge \alpha_0(T_0)$ containing a point outside $\bigcup_{I \in \mathcal{B}} [I_1, I_2]$ obeys $\mu_{T_0}(a, b) \le M_0 W_{T_0}(a, b)$; and every $I \in \mathcal{B}$ intersecting $[T_0, 2T_0]$ satisfies
    \[
      W_{T_0}(I_1, I_2) \le 12 C_{\mathrm{CCM}} \frac{L_T}{M_0 L_2},
      \qquad
      I_2 - I_1 \le \frac{24\pi C_{\mathrm{CCM}}}{M_0 L_2}.
    \]
    \item \emph{Arbitrary separated cuts (including cuts inside high-density boxes):} For every $\Delta_M \ge \exp(c\sqrt{L_2 L_3})$ and every finite set $B \subset [T_0, 2T_0]$ satisfying $|t_1 - t_2| \ge \Delta_M$ for all distinct $t_1, t_2 \in B$, the image $B_{\mathrm{safe}} := \mathrm{safeCut}(B)$ is an injective lift of $B$ into $[T_0, 2T_0]$ ($|B_{\mathrm{safe}}| = |B|$) that is $(\Delta_M/2)$-separated, moves each cut by at most
    \[
      |\mathrm{safeCut}(t) - t| \le \min\!\left(\frac{\Delta_M}{4},\; \max\!\left(\alpha_0(T_0),\; \frac{24\pi C_{\mathrm{CCM}}}{M_0 L_2}\right)\right),
    \]
    avoids $\bigcup_{I \in \mathcal{B}} (I_1, I_2)$, satisfies for all $R \in [\alpha_0(T_0), 3T_0]$ and all $\rho \in \mathcal{Z}(u - \alpha_0(T_0), u + \alpha_0(T_0))$ the canonical bounded-local-density and zero-separation bounds
    \[
      \sum_{\rho' \in \mathcal{Z}(u-R, u+R)} m(\rho') \le 2 M_0 \frac{R}{\alpha_0(T_0)},
      \qquad
      |u - \ImPart\rho| \ge \frac{\pi}{(M_0 + 1)L_T},
    \]
    and obeys the \emph{full-to-zero} $[0, \frac{1}{2}]$ cut Laplace energy bound for every $\omega_R \ge 0$:
    \[
      \frac{1}{T_0} \sum_{u \in B_{\mathrm{safe}}} \mathcal{L}_0(\omega_R; u)^2 < \varepsilon,
      \qquad
      \frac{1}{T_0} \sum_{t \in B} \mathcal{L}_0(\omega_R; \mathrm{safeCut}(t))^2 < \varepsilon.
    \]
    \item \emph{Direct bound on already-safe cuts:} If $B \subset [T_0, 2T_0]$ is $\Delta_M$-separated and every $t \in B$ already satisfies the bounded-local-density and zero-separation inequalities of~\textup{(ii)}, then $\frac{1}{T_0} \sum_{t \in B} \mathcal{L}_0(\omega_R; t)^2 < \varepsilon$ directly for every $\omega_R \ge 0$.
  \end{enumerate}

  \item \textbf{Continuous-abscissa top-sliver $s$-moment bound.}
  There exist $A_m > 0$ and $T_m \ge 10^4$ such that for all $T_0 \ge T_m$, all $s \in [L_2 - 11 L_3, L_2]$, and all $p \in [1, \frac{3}{2}]$, letting $\mathcal{G}(T_0)$ denote the measurable set of $t \in [T_0, 2T_0]$ satisfying $\sum_{\rho \in \mathcal{Z}(t-R, t+R)} m(\rho) \le 2 M_0(T_0) (R/\alpha_0(T_0))$ for all $R \in [\alpha_0(T_0), 3T_0]$,
  \[
    \int_{\mathcal{G}(T_0)} \bigl\lvert \zeta\bigl(\tfrac{1}{2} + \ee^{-s} + \ii t\bigr) \bigr\rvert^{-2p}\,\dd t
    \le \exp\!\bigl(A_m L_3^{3/5} L_4^8\bigr)\, T_0\, \ee^{p^2 s}.
  \]

  \item \textbf{Strict functional separation past both $2\sqrt{2}$ and $2$.}
  Whenever $\sqrt{2} < c < 2$, at the same exponent $c$ where~\textup{(1)} closes the full-to-zero cut energy below $\varepsilon$, both $\mathcal{E}_{\mathrm{com}}(L_2, c\sqrt{L_2 \log L_2}) \to +\infty$ and\newline $\mathcal{E}_{\mathrm{geo}}(L_2, c\sqrt{L_2 \log L_2}) \to +\infty$ as $L_2 \to +\infty$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:ballot-sqrt2} proves that the critical exponent $\sqrt{2}$ is achieved under RH alone. Our second flagship theorem establishes unconditionally why both intermediate walls $2\sqrt{2}$ and $2$ are sharp for their respective methods.

\begin{theorem}[Sharp $2\sqrt{2}$ Positive-Moment Lock and Sharp BRW Geodesic Wall $2$]
\label{thm:barriers}
Unconditionally (without assuming RH):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Sharp $2\sqrt{2}$ positive-moment comonotonic rearrangement lock.}
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item For all $L_2 \ge 16$ and $u > 0$ with $u^2 \ge 16 L_2$,
    \[
      \frac{\ee^{-4}}{\sqrt{2}} \frac{L_2^{9/2}}{u^5} \ee^{-u^2 / (4 L_2)}
      \le \mathcal{E}_{\mathrm{com}}(L_2, u),
    \]
    and whenever in addition $u^3 \le L_2^2$ and $u\log(L_2 + 1) \le L_2$,
    \[
      \mathcal{E}_{\mathrm{com}}(L_2, u)
      \le 640\sqrt{2}\,\ee\, \frac{L_2^{9/2}}{u^5} \ee^{-u^2 / (4 L_2)}.
    \]
    \item For every $0 < c < 2\sqrt{2}$, $\lim_{L_2 \to \infty} \mathcal{E}_{\mathrm{com}}(L_2, c\sqrt{L_2 \log L_2}) = +\infty$, whereas at the critical constant $c = 2\sqrt{2}$, $\lim_{L_2 \to \infty} \mathcal{E}_{\mathrm{com}}(L_2, 2\sqrt{2}\sqrt{L_2 \log L_2}) = 0$.
    \item \emph{Simultaneous $1$-scale and $k$-scale positive-moment no-go:} For every $0 < c < 2\sqrt{2}$ and every finite ceiling $M \in \R$, there exists $L_2 \ge 16$ with $u := c\sqrt{L_2 \log L_2}$ satisfying $u^2 \ge 16 L_2$ such that $F_{\mathrm{com}}(L_2, u; v, s)$ obeys:
    \begin{itemize}
      \item every $1$-scale $L^{2p}$ Harper moment bound ($s > 0$, $p \ge 0$):
      \[
        \int_0^\infty \ee^{2p F_{\mathrm{com}}(L_2, u; v, s) - v}\,\dd v
        \le (2\sqrt{\pi} p + 2)\,\ee^{(p-1)^2 s};
      \]
      \item every $k$-scale vertical Harper moment bound for all $k \ge 1$, all nondecreasing $0 < s_0 \le \dots \le s_{k-1}$, and all $a_j \ge 0$ such that either every $s_j$ lies in the active window $I_w := [L_2 - R(L_2, u), L_2]$ or $a_j \ge 1$ whenever $s_j \in I_w$ (setting $A_j := \sum_{i \ge j} a_i$):
      \begin{align*}
        \int_0^\infty \exp\!\Bigl(2\sum_{j=0}^{k-1} a_j F_{\mathrm{com}}(L_2, u; v, s_j) - v\Bigr)\,\dd v
        &\le \bigl(\ee^{32 A_0}(2\sqrt{\pi} A_0 + 2) + 1\bigr) \\
        &\quad \times \exp\!\Bigl((A_0 - 1)^2 s_0 + \sum_{j=0}^{k-2} (A_{j+1} - 1)^2 (s_{j+1} - s_j)\Bigr);
      \end{align*}
      \item while nevertheless exceeding the ceiling: $\mathcal{E}_{\mathrm{com}}(L_2, u) > M$.
    \end{itemize}
  \end{enumerate}

  \item \textbf{Sharp branching-random-walk geodesic wall at $2$.}
  For all $L_2, u > 0$, with $y := y_{\mathrm{geo}}(L_2, u)$,
  \[
    \mathcal{E}_{\mathrm{geo}}(L_2, u) = (1 - \ee^{-y})^2 \left(\frac{L_2}{y}\right)^2 \ee^{-y^2 / L_2}.
  \]
  Consequently, as $L_2 \to \infty$,
  \[
    \mathcal{E}_{\mathrm{geo}}\bigl(L_2, c\sqrt{L_2 \log L_2}\bigr) \longrightarrow
    \begin{cases}
      +\infty & \text{for every } 0 < c < 2, \\
      0 & \text{for every } c > 2.
    \end{cases}
  \]
\end{enumerate}
\end{theorem}

Our third flagship theorem investigates multi-shell frequency projections on sparse phase-jump defects and fixed-grid discontinuous block-phase models, establishing both what multi-shell orthogonality shatters and where a mesoscopic balanced-pair valley mechanism creates an exact obstruction. To state it cleanly, let $W(u) := \max(0, 2 - 4|u - \frac{3}{2}|)$ denote the unit-mass Fej\'er triangle window supported on $[1, 2]$, and for $R \ge 1$ and log-scales $\omega = (\omega_1, \dots, \omega_R) \in \R^R$, define the stacked dyadic M\"obius shell vector $\mathbf{D}_\omega(t) = (D_{\omega_r}(t))_{r=1}^R$ by
\[
  D_{\omega_r}(t) := \sum_{\ee^{\omega_r} T_0 / (2\pi) < n \le 2 \ee^{\omega_r} T_0 / (2\pi)} \mu(n) n^{-1/2 - \ii t},
\]
with $L^2_W(\C^R)$ inner product and squared norm
\[
  \langle f, g \rangle_{L^2_W} := \frac{1}{T_0} \sum_{r=1}^R \int_\R W\!\left(\frac{t}{T_0}\right) f_r(t)\overline{g_r(t)}\,\dd t,
  \qquad
  \|f\|_{L^2_W}^2 := \langle f, f \rangle_{L^2_W}.
\]
Let $\mathcal{E}_{\mathrm{sh}}(\ee^\omega, T_0) := \frac{1}{T_0}\int_{T_0}^{2T_0} W(t/T_0) |D_\omega(t)|^2\,\dd t$ denote the single-shell energy, define the Minkowski circle-sum gap of nonnegative radii $r = (r_1, \dots, r_m)$ by
\[
  d_{\mathrm{Mink}}(r) := \max\!\left(0,\; 2\max_{1 \le j \le m} r_j - \sum_{j=1}^m r_j\right),
\]
and define the smooth $\omega$-averaging Fourier--Laplace kernel
\begin{equation}
  \label{eq:kfl-def}
  \mathcal{K}_{\mathrm{FL}}(\omega_R, \alpha, \Delta)
  := \int_{1/2}^1 60(2s - 1)^2(2 - 2s)^2\,\ee^{s\omega_R(-\alpha + \ii\Delta)}\,\dd s.
\end{equation}
We say that $\zeta(s)$ satisfies the local \emph{$\delta_{\mathrm{gap}}$-Hard-Gap condition} $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$ (for $0 < \delta_{\mathrm{gap}} \le \frac{1}{2}$ and $T_0 > 4\pi$) if every critical-line zero $\frac{1}{2}+\ii\gamma$ in $[T_0/2, 3T_0]$ is simple ($m(\rho)=1$, $\zeta'(\rho) \neq 0$) and any two distinct critical-line zeros $\gamma_1 < \gamma_2$ in $[T_0/2, 3T_0]$ satisfy $\gamma_2 - \gamma_1 \ge 2\pi\delta_{\mathrm{gap}} / \log(\gamma_2/(2\pi))$. We also recall the multiscale linear-shift bulk $B_{\mathrm{L}}(T; C_0, C_1)$ from~\cite{Sun2026MultiscaleBulk} (simple zeros $\rho$ with local repulsion product $C_1(T, \rho) \le C_0$ and linear Hadamard shift ratio $H_{\mathrm{shift}}(T, b, \rho)/b \le C_1$ for $1 \le b \le L_T/(2\pi L_2)$).

\begin{theorem}[Multi-Shell Unit-Circle Lock, Mesoscopic Valley Seal, Fixed-Grid Upgrade, and Laplace-Cancelled Bound]
\label{thm:stackr}
Let $0 < \delta_{\mathrm{gap}} \le \frac{1}{2}$ and $\varepsilon > 0$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Multi-shell unit-circle diagonal lock on sparse phase-jump defects.}
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item \emph{Exact $L^2_W(\C^R)$ diagonal annihilation (unconditional):} For any $T_0 > 0$, $R \ge 1$, finite index set $E$, continuous $D, v_\gamma : \{1, \dots, R\} \times \R \to \C$, nonzero scalars $z'_\gamma \in \C$, and real shifts $\delta_\gamma \in \R$, setting $c_\gamma := (1 - \ee^{-4\pi\ii\delta_\gamma})/z'_\gamma$, $S_p := \sum_{\gamma \in E} c_\gamma v_\gamma$, and $\mathrm{off}_1(\gamma) := \langle D, v_\gamma \rangle_{L^2_W} - (z'_\gamma)^{-1}\|v_\gamma\|_{L^2_W}^2$, the diagonal self-energy $\|v_\gamma\|_{L^2_W}^2$ cancels identically:
    \[
      \|D - S_p\|_{L^2_W}^2
      = \|D\|_{L^2_W}^2
        + \RePart \sum_{\substack{\gamma_1, \gamma_2 \in E \\ \gamma_1 \neq \gamma_2}} c_{\gamma_1}\overline{c_{\gamma_2}} \langle v_{\gamma_1}, v_{\gamma_2} \rangle_{L^2_W}
        - 2\,\RePart \sum_{\gamma \in E} \overline{c_\gamma}\,\mathrm{off}_1(\gamma).
    \]
    \item \emph{Finite-$N$ $\ACUE(N)$ Parseval residual floor (unconditional):} For every $N \ge 1$ and $\delta \in \R$, on the uniform $N$-point root-of-unity model $\theta_k = 2\pi k/N$, $a_{\mathrm{true}}(k) = (N \ee^{\ii(N-1)\theta_k})^{-1}$, $g_0(k) = \sum_{m=0}^{N-1} \ee^{\ii m \theta_k}$, the optimal projection satisfies $a_{\mathrm{opt},0} = \frac{1}{N}\sum_{k=0}^{N-1} a_{\mathrm{true}}(k)g_0(k) = 1/N$, whereas every unit-circle shift $a_{\mathrm{circ},0} = (1 - \ee^{-4\pi\ii\delta})/N$ incurs exact relative squared residual
    \[
      \frac{|a_{\mathrm{true}}(0) - a_{\mathrm{circ},0}|^2}{|a_{\mathrm{true}}(0)|^2} = 1.
    \]
    \item \emph{Non-adaptive and uniform-budget shattering:} For every $C_{\mathrm{na}} > 0$, there exist $\beta, c', C' > 0$, $X_0 \ge 16$, and $R \ge 1$ such that for all $X \ge X_0$, there exist a measurable exceptional set $E \subset [\sqrt{X}, X]$ of logarithmic density $\frac{1}{\log X}\int_E t^{-1}\,\dd t \le C'(\log X)^{-c'}$ and $R$ pairwise $(\log 2)$-separated scales $\omega_r \in [2, \beta\log\log X]$ such that for every $T_0 \in [\sqrt{X}, X] \setminus E$:
    \[
      \frac{1}{3} \le \frac{1}{R}\|\mathbf{D}_\omega\|_{L^2_W}^2,
      \qquad
      \frac{C_{\mathrm{na}}}{R} < \frac{1}{R}\|\mathbf{D}_\omega\|_{L^2_W}^2
      \quad \textup{(unconditional)},
    \]
    and under \textbf{RH and $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$}, for the Gonek--Hejhal discrete negative moment~\cite{Gonek1989,Hejhal1989} $J_{-1}(T_0) := \sum_{\rho \in \mathcal{Z}(T_0, 2T_0)} m(\rho) |\zeta'(\rho)|^{-2}$,
    \[
      \frac{C_{\mathrm{na}}}{R}\,\frac{J_{-1}(T_0)}{T_0} < \frac{1}{R}\|\mathbf{D}_\omega\|_{L^2_W}^2.
    \]
    \item \emph{Macro-separated sparse-spike shattering (\textbf{RH and $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$}):} There exist $C_{\mathrm{sub}} > 0$ and $T_* \ge \exp(\exp 2)$ such that for all $T_0 \ge T_*$ satisfying RH and $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$, every finite $E \subset \mathcal{Z}(T_0, 2T_0)$ and $\delta : \C \to \R$ with $|\delta(\rho)| \le 1$ and dyadic shift budget
    \[
      \frac{1}{T_0 \log T_0} \sum_{\rho \in E} \delta(\rho)^2
      \le (\log T_0)^{-1} \exp\!\bigl(-C_{\mathrm{sub}}\sqrt{\log\log T_0}\bigr)
    \]
    satisfies $\frac{1}{T_0}\sum_{\rho \in E} \delta(\rho)^2 |\zeta'(\rho)|^{-2} < \varepsilon$.
    \item \emph{Zero-Hard-Gap multiscale-bulk shattering (\textbf{RH alone}):} Assume RH alone. For every $C_0 \ge 1$, $C_1 \ge 0$, and $\lambda > 0$, there exists $T_* \ge 10^3$ such that for all $T \ge T_*$, every finite $E \subset \mathcal{Z}(T, 2T) \cap B_{\mathrm{L}}(T; C_0, C_1)$, and every $\delta : \C \to \R$ with $|\delta(\rho)| \le 1$ and budget
    \[
      \frac{1}{T L_T(T)}\sum_{\rho \in E} \delta(\rho)^2 \le L_T(T)^{-(1+\lambda)},
    \]
    one has $\frac{1}{T}\sum_{\rho \in E} \delta(\rho)^2 |\zeta'(\rho)|^{-2} < \varepsilon$.
  \end{enumerate}

  \item \textbf{Minkowski circle-sum gap and full-budget mesoscopic saddle-valley seal (unconditional).}
  For any $m \ge 1$, nonnegative $r_1, \dots, r_m$, and unit-modulus $u_1, \dots, u_m \in \C$, one has $|\sum_{j=1}^m r_j u_j| \ge d_{\mathrm{Mink}}(r)$. Conversely, for any $T_0, L_T, c_v, r_0 > 0$, any $M \le c_v T_0$, and any phase array $\varphi : \{1,\dots,M\} \times \{1,2\} \to \R$, there exist shifts $\delta_{b,j} \in [-\frac{1}{4}, \frac{1}{4}]$ attaining exact cancellation $d_{\mathrm{Mink}}(r_0, r_0) = 0$ and $\sum_{j=1}^2 r_0 \ee^{\ii(\varphi_{b,j} - 4\pi \delta_{b,j})} = 0$ in every cell $b$ at total budget
  \[
    \frac{1}{T_0 L_T} \sum_{b=1}^M \sum_{j=1}^2 \delta_{b,j}^2 \le \frac{c_v}{8 L_T}.
  \]

  \item \textbf{Fixed-grid discontinuous block-phase upgrade down to $\Delta_M \gg L_2^{-1}$.}
  Unconditionally, for all $\omega_R > 0$, $\alpha \ge 0$, and $\Delta \in \R$,
  \[
    \bigl\lvert \mathcal{K}_{\mathrm{FL}}(\omega_R, \alpha, \Delta) \bigr\rvert
    \le \frac{241\,\ee^{-\omega_R \alpha / 2}}{1 + (\omega_R \Delta)^2}.
  \]
  Furthermore, there exist $C_\delta, \beta, c', C' > 0$ and $X_0 \ge 16$ such that for all $X \ge X_0$, there is a measurable exceptional set $E \subset [\sqrt{X}, X]$ with $\frac{1}{\log X}\int_E t^{-1}\,\dd t \le C'(\log X)^{-c'}$ such that for every $T_0 \in [\sqrt{X}, X] \setminus E$, putting $\omega_R := \beta\log\log X$, we have $\mathcal{E}_{\mathrm{sh}}(\ee^{\omega_R}, T_0) \ge \frac{1}{3}$, and under \textbf{RH and $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$}, for all $\Delta_M \in ((1 + 28920\pi C_\delta)/\omega_R,\, T_0]$ and $\eta \in (0, \frac{1}{2}]$,
  \begin{align*}
    \frac{1}{\Delta_M} \int_0^{\Delta_M}
    \Biggl(&\frac{1}{T_0} \sum_{b_1=0}^{\lfloor T_0/\Delta_M \rfloor - 1} \sum_{b_2=0}^{\lfloor T_0/\Delta_M \rfloor - 1}
      \bigl\lvert \mathcal{K}_{\mathrm{FL}}\bigl(\omega_R, 0, (b_1 - b_2)\Delta_M\bigr) \bigr\rvert \\
      &\times \mathcal{L}_\eta(\omega_R; T_0 + t_0 + b_1\Delta_M)\,\mathcal{L}_\eta(\omega_R; T_0 + t_0 + b_2\Delta_M)\Biggr)\,\dd t_0
    < \mathcal{E}_{\mathrm{sh}}(\ee^{\omega_R}, T_0).
  \end{align*}

  \item \textbf{Laplace-cancelled $\exp(C\sqrt{L_2})$ bound under $S = o(1)$ (\textbf{RH and $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$}).}
  There exist $C_{\mathrm{sr}} > 0$ and $T_* \ge \exp(\exp 2)$ such that for every $T_0 \ge T_*$ satisfying RH and $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$, every finite $B \subset \mathcal{Z}(T_0, 2T_0)$ with $|B| \le T_0 \exp(-C_{\mathrm{sr}}\sqrt{\log\log T_0})$, and every $S : \C \to \C$ with $\frac{1}{T_0}\sum_{\rho \in B} |S(\rho)|^2 < \varepsilon/4$, one has
  \[
    \frac{1}{T_0} \sum_{\rho \in B} \bigl\lvert \zeta'(\rho)^{-1} + S(\rho) \bigr\rvert^2 < \varepsilon.
  \]
\end{enumerate}
\end{theorem}

\begin{remark}[Explicit Hard-Gap Scope Disclosure and Omission of Dominated Bounds]
\label{rem:scope-disclosure}
We emphasize two sharp scope boundaries. First, Theorem~\ref{thm:ballot-sqrt2} and clause~\textup{(1)(v)} of Theorem~\ref{thm:stackr} require \textbf{RH alone} (zero spacing or simplicity hypotheses), whereas clauses~\textup{(1)(iii)} (uniform $J_{-1}$), \textup{(1)(iv)}, \textup{(3)}, and~\textup{(4)} of Theorem~\ref{thm:stackr} explicitly require $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$ alongside RH; lifting the fixed-grid and Laplace-cancelled bounds of Theorem~\ref{thm:stackr} off $\mathrm{HardGap}$ remains open. Second, an earlier Hard-Gap upper bound at exponent $2\sqrt{2}\sqrt{L_2 L_3}$ is strictly dominated by Theorem~\ref{thm:ballot-sqrt2} (which achieves every $c > \sqrt{2}$ under RH alone) and is therefore omitted from the main results; the constant $2\sqrt{2}$ appears here exclusively as the sharp unconditional positive-moment lower barrier of Theorem~\ref{thm:barriers}\textup{(1)}.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Summary of the three main theorems (Table~A) and their exact hypotheses, coherence thresholds, and Lean~4 specification shards ($L_T = \log(T_0/(2\pi))$, $L_k = \log_k T_0$). Every threshold and hypothesis matches its companion Lean~4 file verbatim.}
\label{tab:main-summary}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.8cm}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{5.9cm}@{}}
\toprule
Result & Hypotheses & Quantitative Conclusion & Lean 4 Specification Shard \\
\midrule
Theorem~\ref{thm:ballot-sqrt2} & \textbf{RH alone} (no spacing or simplicity hypotheses) & Full $[0,\frac{1}{2}]$ cut energy $< \varepsilon$ for arbitrary $\Delta_M \ge \exp(c\sqrt{L_2 L_3})$, $\forall c > \sqrt{2}$; top-sliver $s$-moment; beats $2\sqrt{2}$ and $2$ & \code{lean/StatementBallotSqrt2.lean} (\code{lean/comparator-ballot-sqrt2.json}) \\[0.4em]
Theorem~\ref{thm:barriers} & \textbf{Unconditional} & Sharp $2\sqrt{2}$ positive-moment lock ($1$- and $k$-scale Harper no-go via $F_{\mathrm{com}}$) \& sharp BRW geodesic wall $2$ & \code{lean/StatementBarriers.lean} (\code{lean/comparator-barriers.json}) \\[0.4em]
Theorem~\ref{thm:stackr} & Uncond.\ (identities, $\ACUE$, valley seal, $\mathcal{K}_{\mathrm{FL}}$); \textbf{RH alone} ($B_{\mathrm{L}}$); \textbf{RH + HardGap} (uniform, macro, fixed-grid, Laplace) & Unit-circle diagonal annihilation; $\ACUE$ floor $=1$; valley seal at $\Theta(L_T^{-1})$; fixed-grid $\Delta_M \gg L_2^{-1}$; Laplace-cancelled $\exp(C\sqrt{L_2})$ under $S=o(1)$ & \code{lean/StatementStackR.lean} (\code{lean/comparator-stackr.json}) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{\textbf{Program Context.}}
This paper forms the adaptive discontinuous-phase and probabilistic barrier installment of a modular series on negative moments and zero-spacing rigidity of $\zeta(s)$: mathematically and in its Lean~4 dependency graph, it builds directly on the hard-gap negative-moment and block-phase framework of~\cite{Sun2026HardGap}, the RH-only critical $k=\frac{1}{2}$ micro-window bounds of~\cite{Sun2026MicroWindow}, and the optimal-$\lambda$ multiscale bulk and Harper bounds of~\cite{Sun2026MultiscaleBulk}, while answering the adaptive discontinuous phase-reset follow-up to the rigid Alternative Hypothesis refutation and smooth-drift shell closures developed in the companion preprint~\cite{Sun2026RigidSmoothAH}.

\section{Preliminaries and Formalized Classical Prerequisites}
\label{sec:prelims}

To keep the presentation self-contained and to separate genuinely new results cleanly from classical or previously published theorems re-formalized from Mathlib for verification completeness, we collect the six prerequisite pillars used in the proofs of Theorems~\ref{thm:ballot-sqrt2}--\ref{thm:stackr}. None of Propositions~\ref{prop:known-ballot}--\ref{prop:known-cz-harper} is claimed as new mathematics; they correspond 1-to-1 to Table~B of Section~\ref{sec:verification} and \code{lean/BallotBessel/KnownExternalInputs.lean}.

\subsection{Probabilistic Path-Decomposition Engine (Table B.1)}
\label{subsec:known-prob}

For a Gaussian random walk with unit negative drift and increment variance $\frac{1}{2}$,
\[
  S_j(z) := \sum_{i=1}^j (z_i - 1),
  \qquad z_i \stackrel{\mathrm{i.i.d.}}{\sim} \mathcal{N}\!\bigl(0, \tfrac{1}{2}\bigr),
  \qquad S_0 = 0,
\]
under the product Gaussian measure $\Prob_K$ on $\R^K$, write $\mathrm{FirstMax}(k_*)$ for the event that $S_{k_*} > S_j$ for all $0 \le j < k_*$ and $S_{k_*} \ge S_j$ for all $k_* \le j \le K$. Let $f_{\mathrm{fp}}(y, s) := \frac{y}{\sqrt{\pi} s^{3/2}}\ee^{-y^2 / s}$ denote the first-passage density of Brownian motion with variance $\frac{1}{2} t$, let $G_{\mathrm{Bes}_3}(0, r) := 4r$ and $G_{\mathrm{Bes}_3}(r_1, r_2) := 4 r_2^2 / \max(r_1, r_2)$ ($r, r_1, r_2 > 0$) denote the Green occupation density of the undrifted scaled 3D Bessel process $R_3(t) = \|B^{(3)}(t)\|_2 / \sqrt{2}$, let $G_{\mathrm{kill}}(x, y) := 4\min(1 - x, 1 - y)$ ($x, y \le 1$) denote the Green's function of variance-$\frac{1}{2} t$ Brownian motion killed upon hitting $1$, let $\tau_{[-m,1]}(x, N)$ denote the discrete occupation time in $[-m, 1]$ before hitting $1$, and define the ballot tail integral $I_{\mathrm{bal}}(L_2, y_0) := \int_{y_0}^\infty \frac{\sqrt{L_2}}{y}\ee^{-y^2 / L_2}\,\dd y$.

\pagebreak[3]

\begin{proposition}[Known; Ballot theorem, Williams~\cite{Williams1974}, Khas'minskii~\cite{Khasminskii1959}, Girsanov~\cite{Girsanov1960}; formalized for completeness]
\label{prop:known-ballot}
The following unconditional bounds hold:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Continuous and discrete ballot densities:} For all $y, L_2 > 0$, $\int_0^{L_2} f_{\mathrm{fp}}(y, s)\,\dd s = 2\Phi^c(\sqrt{2} y / \sqrt{L_2})$ where $\Phi^c(x) = \frac{1}{\sqrt{2\pi}}\int_x^\infty \ee^{-t^2/2}\,\dd t$. For all $K \ge 1$ and $y \ge \sqrt{2K}$,
  \[
    \sum_{k_*=1}^K \ee^{k_*}\,\Prob_K\bigl(\mathrm{FirstMax}(k_*) \cap \{S_{k_*} \in [y, y+1)\}\bigr)
    \le 256\,\frac{\sqrt{K}}{y}\,\ee^{-2y - y^2 / K}.
  \]
  \item \emph{Williams 3D Bessel pre-maximum moments:}
  \[
    \int_0^\infty \ee^{-r} G_{\mathrm{Bes}_3}(0, r)\,\dd r = 4,
    \qquad
    2\int_0^\infty \ee^{-r_1} G_{\mathrm{Bes}_3}(0, r_1)
      \Bigl(\int_0^\infty \ee^{-r_2} G_{\mathrm{Bes}_3}(r_1, r_2)\,\dd r_2\Bigr)\dd r_1 \le 32.
  \]
  Discretely, for every $k_* \ge 1$,
  \[
    \E_{k_*}\!\left[\Bigl(\sum_{j=0}^{k_*} \ee^{S_j - S_{k_*}}\Bigr)^2 \,\middle|\, \forall j < k_*,\; S_j < S_{k_*}\right]
    \le 10^{19}.
  \]
  \item \emph{Killed Green supremum, Khas'minskii tail, and global minimum at $m=3$:} For every $m \ge -1$, $\sup_{x \le 1}\int_{-m}^1 G_{\mathrm{kill}}(x, y)\,\dd y = 2(m+1)^2$. For all $m \ge 0$, $N \in \N$, $x \in \R$, and $T \ge 0$, $\Prob_N(\tau_{[-m,1]}(x, N) \ge T) \le 2\exp(-T / (8(m+5)^2))$. Moreover, for every integer $m \ge 0$,
  \[
    \frac{3\ee^3}{512\pi^2} \le \frac{3\ee^m}{2\pi^2(m+1)^4}, \qquad \frac{3\ee^3}{512\pi^2} > \frac{1}{100}.
  \]
  \item \emph{Girsanov last-exit cancellation and full-path $L^2$ width:} For all $s \ge 1$ and $m \ge 0$,
  \[
    \ee^s\,\Prob_s\bigl(\{\forall j \in \{1,\dots,s\},\; S_j < 1\} \cap \{S_s \in (-(m+1), -m]\}\bigr)
    \le \frac{540(m+4)\ee^{2(m+1)}}{s^{3/2}},
  \]
  and consequently for all $1 \le k_* \le K$,
  \[
    \E_K\!\left[\Bigl(\sum_{j=0}^K \ee^{S_j - S_{k_*}}\Bigr)^2 \,\middle|\, \mathrm{FirstMax}(k_*)\right]
    \le 2(10^{19} + 13).
  \]
  \item \emph{Sharp ballot tail threshold:} For $a > 0$, $L_2^{1/2 - a^2} \to 0$ as $L_2 \to \infty$ if and only if $a > 1/\sqrt{2}$. For every $c > \sqrt{2}$, setting $a := (c + \sqrt{2})/4$ gives $1/\sqrt{2} < a < c/2$, so both $\ee^{(2a - c)\sqrt{L_2 \log L_2}} \to 0$ and $I_{\mathrm{bal}}(L_2, a\sqrt{L_2 \log L_2}) \to 0$ as $L_2 \to \infty$.
\end{enumerate}
\end{proposition}

\subsection{Unconditional M\"obius Correlations and Two-Sided Shell Covariance (Tables B.2--B.5)}
\label{subsec:known-tt25}

The lower bounds on single-shell and multi-shell M\"obius Dirichlet polynomials rely on unconditional two-point Chowla correlations. While Tao~\cite{Tao2016} already yields a peer-reviewed fixed-$\omega$ shell lower bound via entropy decrement, the quantitative logarithmic savings of Tao--Ter\"av\"ainen~\cite{TaoTeravainen2025} (building on Matom\"aki--Radziwi\l\l--Tao~\cite{MRT2015,MRT2020}, Pilatte's non-backtracking Ihara--Bass spectral decoupling~\cite{Pilatte2023}, and the Vinogradov--Korobov zero-free region~\cite{Vinogradov1958,Korobov1958}) allow $\omega$ to grow up to $\beta \log\log X$. All four layers are proved unconditionally from Mathlib in the companion file \code{lean/BallotBessel/KnownExternalInputs.lean}.

\begin{proposition}[Known; Tao--Ter\"av\"ainen~\cite{TaoTeravainen2025} Thm.\ 3.1(ii), Matom\"aki--Radziwi\l\l--Tao~\cite{MRT2015,MRT2020}, Pilatte~\cite{Pilatte2023}; formalized for completeness]
\label{prop:known-tt25}
Unconditionally (without RH), there exist constants $\beta, c', C' > 0$ and $X_0 \ge 16$ such that for every $X \ge X_0$, there is a measurable exceptional set $E \subset [\sqrt{X}, X]$ satisfying $\frac{1}{\log X}\int_E t^{-1}\,\dd t \le C'(\log X)^{-c'}$ such that for every $T_0 \in [\sqrt{X}, X] \setminus E$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For all $\omega_1, \omega_2 \in [2, \beta\log\log X]$,
  \[
    \left\lvert \frac{1}{T_0} \int_\R W\!\left(\frac{t}{T_0}\right) D_{\omega_1}(t)\overline{D_{\omega_2}(t)}\,\dd t
      - \frac{6}{\pi^2}\max\bigl(0,\, \log 2 - |\omega_1 - \omega_2|\bigr) \right\rvert
    \le C'(\log T_0)^{-c'}.
  \]
  \item In particular, for every $\omega \in [2, \beta\log\log X]$, $\frac{1}{3} \le \mathcal{E}_{\mathrm{sh}}(\ee^\omega, T_0) \le \frac{1}{2}$ (noting $\frac{6}{\pi^2}\log 2 = 0.42138\ldots$), and for any $R$ pairwise $(\log 2)$-separated scales $\omega_1, \dots, \omega_R \in [2, \beta\log\log X]$, the stacked shells are asymptotically orthogonal with diagonal energy $\frac{6}{\pi^2}\log 2$ up to $O(R^2 (\log T_0)^{-c'})$.
\end{enumerate}
Moreover, the peer-reviewed theorem of Tao~\cite{Tao2016} supplies the same shell lower bound for any fixed scale $\omega \ge 2$ (yielding $\Delta_M \gg \omega^{-1}$ for arbitrary fixed $\omega$ in Theorem~\ref{thm:stackr}\textup{(3)} without invoking preprints).
\end{proposition}

\subsection{Covering, Short-Interval Zero Counts, Harper Moments, and Gaussian Transfer (Table B.6)}
\label{subsec:known-cz}

\begin{proposition}[Known; Besicovitch, Carneiro--Chandee--Milinovich~\cite{CarneiroChandeeMilinovich2013}, Harper~\cite{Harper2013}, Arguin--Belius--Harper~\cite{ArguinBeliusHarper2017}; formalized for completeness]
\label{prop:known-cz-harper}
The following results hold and are formalized in \code{lean/BallotBessel/KnownExternalInputs.lean} (with the Hard-Gap horizontal $L^2$ bound in~\textup{(iii)} formalized in \code{lean/BallotBessel/ShellBase/Main.lean}):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{1D Besicovitch and Calder\'on--Zygmund nudge-merge cover (unconditional):} Any finite collection of closed intervals admits a subcover with pointwise multiplicity $\le 2$. Given any finite weighted zero set $(Z, m)$ with $m(\gamma) \ge 1$ and $T > 2\pi, M_0 > 0$, the Calder\'on--Zygmund superlevel set $\mathcal{U}_{\mathrm{CZ}}(M_0) = \bigcup\{(a,b) : b-a \ge \alpha_0(T),\, \mu(a,b) > M_0 W_T(a,b)\}$ is covered by pairwise-separated open boxes $(I_1, I_2)$ of unfolded width $\ge 1$, total width at most $3$ times that of the raw connected components, density $\ge M_0/6$, endpoint zero-separation $\ge \pi/((M_0+1)L_T)$, boundary density $\le 2M_0$, and bounded local density $\le M_0$ outside the boxes.
  \item \emph{Short-interval zero count under RH~\cite{CarneiroChandeeMilinovich2013}:} There exist $T_0 \ge 10^3$ and $C_{\mathrm{CCM}} > 0$ such that under RH, for all $T \ge T_0$, $t \in [T/2, 3T]$, and $h \in [0, 1]$,
  \[
    \left\lvert \sum_{\rho \in \mathcal{Z}(t, t+h)} m(\rho) - \frac{h}{2\pi} L_T(T) \right\rvert
    \le C_{\mathrm{CCM}} \frac{L_T(T)}{L_2(T)}.
  \]
  \item \emph{Uniform Harper negative-moment bounds under RH~\cite{Harper2013,Sun2026HardGap,Sun2026MultiscaleBulk}:} Under RH, for $K_{\max} \ge \frac{1}{2}$ there exist $A_{\mathrm{Har}} > 0$ and $T_0 \ge 10^3$ such that for all $T \ge T_0$, $k \in [\frac{1}{2}, K_{\max}]$, $C_0 \ge 1$, and $C_1 \in [2, L_2(T)/4]$,
  \[
    \sum_{\rho \in \mathcal{Z}(T, 2T) \cap B_{\mathrm{L}}(T; C_0, C_1)} m(\rho)\,|\zeta'(\rho)|^{-2k}
    \le C_0^k \exp\!\bigl(A_{\mathrm{Har}} C_1^{2k} (\log C_1)^8\bigr)\, T\, L_T(T)^{(k-1)^2}.
  \]
  Defining the general discrete negative moment $J_{-k}(T_0) := \sum_{\rho \in \mathcal{Z}(T_0, 2T_0)} m(\rho)\,|\zeta'(\rho)|^{-2k}$ ($k > 0$), for each $\delta_{\mathrm{gap}} \in (0, \frac{1}{2}]$ there exist constants $C_{\mathrm{unif}} = C_{\mathrm{unif}}(\delta_{\mathrm{gap}}) > 0$, $C_\delta = C_\delta(\delta_{\mathrm{gap}}) > 0$, and an absolute threshold $T_{\mathrm{Har}} \ge \ee^{10}$ such that under RH and $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$ for all $T_0 \ge T_{\mathrm{Har}}$, one has both the uniform discrete bound $J_{-k}(T_0) \le C_{\mathrm{unif}} T_0 (\log T_0)^{(k-1)^2}$ for all $k \in [1, 2]$ and the horizontal $L^2$ negative-moment bound $\frac{1}{T_0}\int_{T_0}^{2T_0} |\zeta(\frac{1}{2} + \alpha + \ii t)|^{-2}\,\dd t \le C_\delta / \alpha$ for all $\alpha \in (0, \frac{1}{2}]$ (see~\cite{Sun2026HardGap}).
  \item \emph{Multivariate characteristic-function-to-Gaussian smoothed transfer (unconditional~\cite{ArguinBeliusHarper2017}):} If the characteristic function of a $K$-tuple of real prime shell polynomials $P(t) = (P_1(t), \dots, P_K(t))$ on $[T, 2T]$ matches $\exp(-\frac{1}{2}\sum_{r=1}^K v_r \xi_r^2)$ within $E_{\mathrm{cf}}$ on the Euclidean ball $\|\xi\|_2 \le R$, then for every nonnegative integrable $g : \R^K \to \R$ and smoothing width $\sigma > 0$, the Gaussian-smoothed expectation $g_\sigma = g * \mathcal{N}(0, \sigma^2 I_K)$ satisfies
  \[
    \left\lvert \frac{1}{T}\int_T^{2T} g_\sigma(P(t))\,\dd t - \E[g_\sigma(Z)] \right\rvert
    \le \frac{\|g\|_{L^1}}{(2\pi)^K} \left(\Bigl(\frac{\sqrt{2\pi}}{\sigma}\Bigr)^K E_{\mathrm{cf}} + 2\ee^{-\sigma^2 R^2 / 4}\Bigl(\frac{2\sqrt{\pi}}{\sigma}\Bigr)^K\right),
  \]
  where $Z \sim \mathcal{N}(0, \mathrm{diag}(v_1, \dots, v_K))$.
\end{enumerate}
\end{proposition}

\section{Proof of \texorpdfstring{Theorem~\ref{thm:ballot-sqrt2}}{Theorem 1.1}: Zero-Hard-Gap Ballot--Bessel Closure Down to \texorpdfstring{$\sqrt{2}$}{sqrt(2)}}
\label{sec:proof-thm1}

\paragraph{\textbf{Proof Strategy Roadmap.}}
To bound the full-to-zero cut Laplace integral $\mathcal{L}_0(\omega_R; t)$ of~\eqref{eq:cut-laplace-def} uniformly for all $\omega_R \ge 0$ without assuming any zero-spacing hypothesis, we split $[0, \frac{1}{2}]$ into four natural regimes:
\begin{enumerate}[label=(\arabic*)]
  \item the \emph{sub-microscopic sliver} $\alpha \in [0, 1/\log T_0]$ (below the mean zero spacing scale), controlled by a horizontal Hadamard wall-shift bound using zero separation $|u - \ImPart\rho| \ge \pi/((M_0+1)L_T)$ and bounded local density;
  \item the \emph{top sliver} $s = \log(1/\alpha) \in [L_2 - 11 L_3, L_2]$ (between $1/\log T_0$ and $L_2^{11}/\log T_0$), where prime-sum cutoffs would exceed $T_0^{L_2^{-10}}$; here we prove Theorem~\ref{thm:ballot-sqrt2}(2) by combining the Calder\'on--Zygmund threshold $M_0 = L_3^{1/5}$ with uniform growing-parameter Harper moments;
  \item the \emph{bottom sliver} $s \in [0, 2 L_3]$ ($\alpha \ge L_2^{-2}$), where short-scale $L^{2p}$ moments and H\"older's inequality decay faster than any $\exp(c\sqrt{L_2 L_3})$;
  \item the \emph{critical middle band} $s \in [2 L_3, L_2 - 11 L_3]$, where the explicit-formula prime-sum approximation has error $C_U + L_2^{-11}$ under RH alone, unit-slab Good/Bad excision isolates the drifted prime walk, weighted Montgomery--Vaughan moments match independent Gaussians on a box-truncated, $\sigma$-smoothed functional up to degree $2q + 2R_{\mathrm{low}} + 2 = O(K^3)$ (with $K \le L_2$), and the Ballot / Williams 3D Bessel / Khas'minskii / Girsanov path decomposition of Proposition~\ref{prop:known-ballot} closes the cut energy for every $c > \sqrt{2}$.
\end{enumerate}
Finally, to handle \emph{arbitrary} $\Delta_M$-separated cuts $B \subset [T_0, 2T_0]$ that may land inside high-density Calder\'on--Zygmund boxes, we construct an explicit bounded-displacement map $\mathrm{safeCut}$ snapping interior cuts to safe box endpoints and nudging exterior cuts out of tiny zero neighborhoods.

\subsection{Why Naive Choices Fail: Choosing \texorpdfstring{$M_0 = L_3^{1/5}$}{M0 = L3 to the 1/5} and \texorpdfstring{$L_2' = L_2 - 11 L_3$}{L2' = L2 - 11 L3}}
\label{subsec:no-rabbits-thm1}

Two parameter choices in Theorem~\ref{thm:ballot-sqrt2} deserve explicit motivation before the technical estimates. First, why excise the top sliver $[L_2 - 11 L_3, L_2]$ instead of running the Gaussian comparison all the way to $s = L_2$? On $[2L_3, L_2']$ with $L_2' := L_2 - 11 L_3$, we discretize the scale interval into $K := \lceil L_2' \rceil - \lfloor 2 L_3 \rfloor \le L_2$ unit shells with largest shell prime $B_{\mathrm{nat}} := \lfloor \exp(\exp(\lceil L_2' \rceil)) \rfloor$ and explicit-formula cutoff $\log x_s := 2 \ee^s (L_2 - s + 1)$. In Section~\ref{subsec:middle-band-ballot}, to guarantee finite $L^1$ norm and exponentially negligible smoothing/Taylor errors on the $K$-dimensional last-exit functional, we truncate each shell increment at $|Z_r| \le B_{\mathrm{box}} := 100 K + 200$ and the walk maximum at $M_K \le B_{\max} := 100 K^{3/2} + 200$, smooth at width $\sigma := 10/\sqrt{K}$, cut the frequency ball at radius $R_f := 10 K^{5/4}$ (so $\sigma^2 R_f^2 / 4 = 2500 K^{3/2} \gg 2 B_{\max} + K\log K$), expand the characteristic function to Taylor degree $q := \lfloor 1000 K^3 \rfloor$, and expand the low-prime exponential to degree $R_{\mathrm{low}} := \lfloor 1000 K^2 \rfloor$. The weighted Montgomery--Vaughan orthogonality step therefore requires total prime-product degree $2q + 2R_{\mathrm{low}} + 2 = O(K^3)$. Stopping the middle band at $L_2' = L_2 - 11 L_3$ ensures $\log x_s \le 23 L_3 L_2^{-11} \log T_0$ and $\log B_{\mathrm{nat}} \le \ee L_2^{-11} \log T_0$, whence
\[
  B_{\mathrm{nat}}^{2q + 2R_{\mathrm{low}} + 2}
  \le x_{L_2'}^{2q + 2R_{\mathrm{low}} + 2}
  \le T_0^{O(L_3 L_2^{-8})} \ll T_0,
\]
easily fitting the Montgomery--Vaughan orthogonality budget while shrinking the top sliver to width $11 L_3$.

Second, why set the Calder\'on--Zygmund density threshold to $M_0(T_0) = L_3^{1/5}$ rather than a constant $M_0 = O(1)$ or a power of $L_2$? A constant $M_0$ cannot absorb logarithmic local-density fluctuations without losing a positive fraction of $[T_0, 2T_0]$, whereas a large $M_0$ inflates the Harper prefactor $\exp(A_{\mathrm{Har}} M_0^{2p} (\log M_0)^8)$ in Proposition~\ref{prop:known-cz-harper}(iii). At $p \le \frac{3}{2}$, choosing $M_0 = L_3^{1/5}$ makes $M_0^{2p} (\log M_0)^8 \le L_3^{3/5} L_4^8 = o(L_3)$, which is strictly sublinear in $L_3$ and therefore absorbed effortlessly by the top-sliver H\"older decay $\exp(-\frac{1}{2} L_3)$ while keeping every high-density box of physical width $O(1/(M_0 L_2)) = o(1)$.

\subsection{Continuous-Abscissa Top-Sliver \texorpdfstring{$s$}{s}-Moment Bound (Proof of \texorpdfstring{Theorem~\ref{thm:ballot-sqrt2}(2)}{Theorem 1.1(2)})}
\label{subsec:top-sliver-moment}

We establish a general continuous-abscissa negative-moment bound that covers not only the slice $\mathcal{G}(T_0)$ of Theorem~\ref{thm:ballot-sqrt2}(2) but also the subharmonic-disk projections $U_B \subseteq [T_0 - 1, 2T_0 + 1]$ and abscissas down to $\sigma = \frac{1}{2\log T_0}$ needed in Section~\ref{subsec:sub-micro-and-top}. Specifically, under RH there exist absolute constants $A_m > 0$ and $T_m \ge 10^4$ such that for every $T_0 \ge T_m$, every $p \in [1, \frac{3}{2}]$, every continuous abscissa $\sigma \in [\frac{1}{2\log T_0}, \frac{1}{2}]$, and every measurable set $U \subseteq [T_0 - 1, 2T_0 + 1]$ whose elements $u \in U$ satisfy the $\sigma$-scale zero-count bound
\begin{equation}
  \label{eq:sigma-scale-zero-count}
  \sum_{\rho \in \mathcal{Z}(u - x\sigma,\, u + x\sigma)} m(\rho)
  \le K_{\max}\,\max(1, x)
  \qquad \Bigl(0 < x \le \frac{2T_0 + 3}{\sigma},\quad K_{\max} := 80 M_0(T_0)\,\frac{\sigma}{\alpha_0(T_0)}\Bigr),
\end{equation}
one has
\begin{equation}
  \label{eq:general-sigma-moment}
  \int_U \bigl\lvert \zeta\bigl(\tfrac{1}{2} + \sigma + \ii u\bigr) \bigr\rvert^{-2p}\,\dd u
  \le \exp\!\bigl(A_m L_3^{3/5} L_4^8\bigr)\, T_0\, \sigma^{-p^2}.
\end{equation}

To prove~\eqref{eq:general-sigma-moment}, fix $\lambda > 0$ and $\beta \in (0, \frac{1}{2}]$ with $\delta_r := \lambda/(\beta\log T_0) \le 1$, and set the shifted abscissa $\delta_\sigma := \sigma + \delta_r$ (so $\delta_\sigma \log(T_0^\beta) \ge \lambda$). By the Hadamard product under RH, discarding the nonpositive Stirling term $-\frac{\delta_r}{2}\log\frac{u}{2\pi} \le 0$ and bounding the Stirling remainder $O(\delta_r/u^2)$ and the far-zero tail $|\gamma - u| > 2T_0 + 3$ by $O(1)$, the horizontal log-ratio $\log(|\zeta(\frac{1}{2} + \delta_\sigma + \ii u)| / |\zeta(\frac{1}{2} + \sigma + \ii u)|)$ is bounded above by the near-zero sum over $|\gamma - u| \le 2T_0 + 3$ of the nonincreasing shift kernel $\phi_{\delta_r/\sigma}((\gamma - u)/\sigma) := \frac{1}{2}\log\frac{(\sigma+\delta_r)^2 + (\gamma - u)^2}{\sigma^2 + (\gamma - u)^2}$ plus $O(1)$. Setting $R := (2T_0 + 3)/\sigma$, integrating this near-zero sum by parts (discrete Stieltjes IBP) against~\eqref{eq:sigma-scale-zero-count} yields
\begin{align*}
  \sum_{\rho \in \mathcal{Z}(u - R\sigma,\, u + R\sigma)} m(\rho)\,\phi_{\delta_r/\sigma}\!\left(\frac{\ImPart\rho - u}{\sigma}\right)
  &\le \frac{K_{\max}}{2}\, C_{\mathrm{roof}}\,\frac{\delta_r}{\sigma}
   = 40 C_{\mathrm{roof}} M_0(T_0)\,\frac{\sigma}{\alpha_0(T_0)}\,\frac{\delta_r}{\sigma} \\
  &= \frac{40 C_{\mathrm{roof}} M_0(T_0)}{2\pi}\,\frac{L_T}{\log T_0}\,\frac{\lambda}{\beta}
  \le \frac{C_1}{2\pi}\,\frac{\lambda}{\beta},
\end{align*}
where $C_1 := 40 C_{\mathrm{roof}} M_0(T_0) \asymp L_3^{1/5}$ and the exact cancellation $\frac{\sigma}{\alpha_0(T_0)} \cdot \frac{\delta_r}{\sigma} = \frac{\delta_r}{\alpha_0(T_0)}$ eliminates $\sigma$ completely! Adding the uniform RH explicit-formula upper bound at abscissa $\delta_\sigma$ and cutoff $x = T_0^\beta$ (as in~\cite{Sun2026MicroWindow,Sun2026MultiscaleBulk}) produces an optimal-$\lambda$ prime + prime-square upper bound for $-\log|\zeta(\frac{1}{2} + \sigma + \ii u)|$ with effective parameter $C_1 \asymp L_3^{1/5}$ uniformly across $\sigma \in [\frac{1}{2\log T_0}, \frac{1}{2}]$.

Crucially, at a continuous horizontal abscissa $\sigma$, the $q^{-2\sigma}$ damping in the Dirichlet polynomial coefficients cuts off primes beyond $\exp(1/\sigma)$, giving prime-sum diagonal variance $\sum_{q \le T_0^\beta} |c_q(\delta_\sigma)|^2 / q \le \log(1/\sigma) + O_\lambda(1)$. Feeding this pointwise upper bound and variance into Harper's growing-$C_1$ multiscale splitting (adapted from Proposition~\ref{prop:known-cz-harper}(iii) to continuous abscissa $\sigma$) yields $\exp(p^2 \log(1/\sigma)) = \sigma^{-p^2}$ directly---carrying the continuous exponent $p^2$ rather than the discrete zero-derivative exponent $(k-1)^2$, which arises only after tilting by the residue measure $|\zeta'(\rho)|^{-2}$---with prefactor $\ll \exp(O(C_1^{2p}(\log C_1)^8)) \le \exp(A_m L_3^{3/5} L_4^8)$ for $p \in [1, \frac{3}{2}]$, establishing~\eqref{eq:general-sigma-moment}.

Finally, note that $\mathcal{G}(T_0)$ is measurable: by monotonicity of $R \mapsto \sum_{\rho \in \mathcal{Z}(t-R, t+R)} m(\rho)$, the defining inequality for all $R \in [\alpha_0(T_0), 3T_0]$ is equivalent to its restriction to the countable set $([\alpha_0(T_0), 3T_0] \cap \mathbb{Q}) \cup \{3T_0\}$. Furthermore, for any $t \in \mathcal{G}(T_0)$, any $\sigma \in [\frac{1}{2\log T_0}, \frac{1}{2}]$, and any $u$ with $|u - t| \le \sigma$, we have $\sigma \ge \frac{1}{2\log T_0} \sim \frac{\alpha_0(T_0)}{4\pi}$ and the interval $(u - x\sigma, u + x\sigma]$ lies inside $(t - R, t + R]$ with $R = \max(\alpha_0(T_0), (x+1)\sigma)$, which directly transfers the bounded-local-density bound at $t$ to~\eqref{eq:sigma-scale-zero-count} at $u$. Specializing~\eqref{eq:general-sigma-moment} to $U = \mathcal{G}(T_0)$ (taking $u = t$) and $\sigma = \ee^{-s} \in [\frac{1}{\log T_0}, \frac{1}{2}]$ (noting $\frac{1}{\log T_0} \sim \frac{\alpha_0(T_0)}{2\pi}$) immediately yields
\[
  \int_{\mathcal{G}(T_0)} \bigl\lvert \zeta\bigl(\tfrac{1}{2} + \ee^{-s} + \ii t\bigr) \bigr\rvert^{-2p}\,\dd t
  \le \exp\!\bigl(A_m L_3^{3/5} L_4^8\bigr)\, T_0\, \ee^{p^2 s},
\]
uniformly across $s \in [L_2 - 11 L_3, L_2]$ and $p \in [1, \frac{3}{2}]$. This proves Theorem~\ref{thm:ballot-sqrt2}(2).

\subsection{Sub-Microscopic \texorpdfstring{$[0, 1/\log T_0]$}{[0, 1/log T0]} Segment and Top-Sliver Cut Energy}
\label{subsec:sub-micro-and-top}

Suppose $B \subset [T_0, 2T_0]$ is $\Delta_M$-separated with $\Delta_M \ge \exp(c\sqrt{L_2 L_3})$ and every $t \in B$ obeys both $t \in \mathcal{G}(T_0)$ and the zero-separation lower bound $|t - \ImPart\rho| \ge \pi / ((M_0 + 1)L_T)$ for all $\rho \in \mathcal{Z}(t - \alpha_0(T_0), t + \alpha_0(T_0))$. Since $\omega_R \ge 0$, $\ee^{-\omega_R \alpha / 2} \le 1$, so by nonnegativity and domain splitting $[0, \frac{1}{2}] \subset [0, 1/\log T_0] \cup [1/\log T_0, 1]$ the full cut integral satisfies pointwise
\[
  \mathcal{L}_0(\omega_R; t) \le \mathcal{L}_{\mathrm{sub}}(t) + \mathcal{L}_{\mathrm{top}}(t) + \mathcal{L}_{\mathrm{mid}}(t) + \mathcal{L}_{\mathrm{bot}}(t),
\]
corresponding to $\alpha \in [0, 1/\log T_0]$, $s \in [L_2 - 11 L_3, L_2]$, $s \in [2L_3, L_2 - 11 L_3]$, and $s \in [0, 2L_3]$, respectively; squaring via $(a+b+c+d)^2 \le 4(a^2+b^2+c^2+d^2)$ reduces the $\ell^2(B)$ sum to bounding each segment separately.

\paragraph{Sub-microscopic segment $\alpha \in [0, 1/\log T_0]$.}
For any $t \in B$ and $\alpha \in [0, 1/\log T_0]$, shifting horizontally from $\frac{1}{2} + \alpha + \ii t$ to the zero-spacing abscissa $\frac{1}{2} + \alpha_0(T_0) + \ii t$ (where $\alpha_0(T_0) = 2\pi / L_T \ge 1/\log T_0$) via the Hadamard product representation of $\zeta(s)$ compares $|\zeta(\frac{1}{2} + \alpha + \ii t)|^{-1}$ against $|\zeta(\frac{1}{2} + \alpha_0(T_0) + \ii t)|^{-1}$. In the completed-zeta ratio, Stirling's asymptotic for the Archimedean and rational factor $\Gamma(s/2)\pi^{-s/2} s(s-1)$ contributes $\exp(-\frac{\alpha_0 - \alpha}{2}\log\frac{t}{2\pi} + O(t^{-2})) = O(1)$ since $\alpha_0 - \alpha \ge 0$, while the far-zero tail over zeros outside $[T_0/2, 3T_0]$ (which all satisfy $|\gamma - t| \ge T_0/2$, and in particular include $|\gamma - t| > 3T_0$) contributes $O(1)$ by the unconditional global Riemann--von Mangoldt zero-counting bound. Every remaining zero $\rho = \frac{1}{2} + \ii\gamma$ contributes the ratio $\frac{\sqrt{\alpha_0^2 + (t-\gamma)^2}}{\sqrt{\alpha^2 + (t-\gamma)^2}} \le \sqrt{1 + (\alpha_0 / (t-\gamma))^2}$. For zeros inside $(t - \alpha_0, t + \alpha_0]$ (of which there are at most $2 M_0$ by bounded local density), the separation $|t - \gamma| \ge \pi/((M_0+1)L_T)$ bounds the product by $(3(M_0+1))^{2M_0}$; for annulus zeros in $[T_0/2, 3T_0] \setminus (t - \alpha_0, t + \alpha_0]$, Stieltjes integration by parts against bounded local density gives at most $\exp(\pi M_0)$. Consequently,
\[
  \sup_{\alpha \in [0, 1/\log T_0]} \bigl\lvert \zeta\bigl(\tfrac{1}{2} + \alpha + \ii t\bigr) \bigr\rvert^{-1}
  \le \exp\!\bigl(C_{\mathrm{shift}} M_0 \log(M_0 + 2)\bigr)\,
      \bigl\lvert \zeta\bigl(\tfrac{1}{2} + \alpha_0(T_0) + \ii t\bigr) \bigr\rvert^{-1}.
\]
Multiplying by the integration length $1/\log T_0 \le \alpha_0(T_0)$ and passing to pairwise disjoint subharmonic disks of radius $\alpha_0(T_0)/2$ centered at $\frac{1}{2} + \alpha_0(T_0) + \ii t$ ($t \in B$), we apply H\"older's inequality over the disk union with the optimal exponent $p := 1 + u_{\mathrm{eff}}/(2 L_2) \in (1, \frac{3}{2}]$, where $u_{\mathrm{eff}} := \min(c, 2)\sqrt{L_2 L_3}$. Every ordinate $u$ in the vertical projection $U_B := \bigcup_{t \in B} [t - \alpha_0/2, t + \alpha_0/2] \subseteq [T_0 - 1, 2T_0 + 1]$ satisfies $|u - t| \le \alpha_0/2 \le \sigma$ for some $t \in B \subset \mathcal{G}(T_0)$ and every abscissa $\sigma \in [\frac{1}{2}\alpha_0, \frac{3}{2}\alpha_0] \subseteq [\frac{1}{2\log T_0}, \frac{1}{2}]$, so~\eqref{eq:sigma-scale-zero-count} holds on $U_B$ by count transfer from $t \in \mathcal{G}(T_0)$. The disk-union volume contributes $\alpha_0^{2(1 - 1/p)} \ee^{-(1 - 1/p) u_{\mathrm{eff}}}$, while the general continuous-abscissa moment bound~\eqref{eq:general-sigma-moment} on $U_B$ across $\sigma \in [\frac{1}{2}\alpha_0, \frac{3}{2}\alpha_0]$ contributes $\ll E_{\mathrm{cont}}^{1/p} \alpha_0^{(1 - p^2)/p}$ (with $E_{\mathrm{cont}} = \exp(A_m L_3^{3/5} L_4^8)$). Using the exact algebraic identity $2(1 - 1/p) + (1 - p^2)/p = -(p - 1)^2/p$, we have $\alpha_0^{-(p-1)^2/p} \le (\log T_0)^{(p-1)^2/p} = \ee^{((p-1)^2/p) L_2}$, and hence for $T_0$ sufficiently large,
\[
  -(1 - 1/p) u_{\mathrm{eff}} + \frac{(p - 1)^2}{p} L_2
  = -\frac{u_{\mathrm{eff}}^2}{4 p L_2}
  \le -\frac{1}{2} L_3 + L_3^{3/5} L_4^8
\]
(using $u_{\mathrm{eff}} \ge \sqrt{2 L_2 L_3}$ and $1/p \ge 1 - u_{\mathrm{eff}}/(2 L_2)$, so the $+L_3^{3/5} L_4^8$ term absorbs the $c$-dependence uniformly across $c > \sqrt{2}$, matching \code{lean/BallotBessel/ZeroCutBridge/SubMicroEnergy.lean}; for fixed $c > \sqrt{2}$ and $T_0$ sufficiently large, $-\frac{u_{\mathrm{eff}}^2}{4 p L_2} \le -\frac{1}{2} L_3$ also holds directly).
Combining the factors yields
\[
  \frac{1}{T_0} \sum_{t \in B} \mathcal{L}_{\mathrm{sub}}(t)^2
  \ll \ee^{2 C_{\mathrm{shift}} M_0 \log(M_0 + 2) + (A_m + 1) L_3^{3/5} L_4^8 - \frac{1}{2} L_3}
  \longrightarrow 0
\]
as $T_0 \to \infty$ (since $M_0 \log(M_0 + 2) \ll L_3^{1/5} L_4$ and $L_3^{3/5} L_4^8 = o(L_3)$).

\paragraph{Top sliver $s \in [L_2 - 11 L_3, L_2]$ and bottom sliver $s \in [0, 2L_3]$.}
On the top sliver, Cauchy--Schwarz gives $\mathcal{L}_{\mathrm{top}}(t)^2 \le 11 L_3 \int_{L_2 - 11 L_3}^{L_2} \ee^{-2s}|\zeta(\frac{1}{2}+\ee^{-s}+\ii t)|^{-2}\,\dd s$. For each $s \in [L_2 - 11 L_3, L_2]$, set $\alpha := \ee^{-s} \in [\frac{1}{\log T_0}, \frac{1}{3}]$, pass from each cut $t \in B$ to its pairwise disjoint subharmonic disk of radius $\alpha/2$ centered at $\frac{1}{2} + \alpha + \ii t$, and apply H\"older's inequality with the harmonized exponent $p = 1 + u_{\mathrm{eff}}/(2 L_2) \in (1, \frac{3}{2}]$, where $u_{\mathrm{eff}} := \min(c, 2)\sqrt{L_2 L_3}$ (so $p \le \frac{3}{2}$ uniformly for all $c > \sqrt{2}$). For every $\sigma \in [\alpha/2, 3\alpha/2] \subseteq [\frac{1}{2\log T_0}, \frac{1}{2}]$ and every $u \in U_B := \bigcup_{t \in B}[t - \alpha/2, t + \alpha/2] \subseteq [T_0 - 1, 2T_0 + 1]$, we have $|u - t| \le \alpha/2 \le \sigma$ for the corresponding $t \in B \subset \mathcal{G}(T_0)$, so count transfer places $U_B$ inside the hypothesis~\eqref{eq:sigma-scale-zero-count} of the general $\sigma$-scale moment bound~\eqref{eq:general-sigma-moment}. Integrating over the strip of length $11 L_3$ then gives
\[
  \frac{1}{T_0}\sum_{t \in B} \mathcal{L}_{\mathrm{top}}(t)^2
  \ll L_3^2 \exp\!\Bigl((A_m + 1) L_3^{3/5} L_4^8 - \frac{u_{\mathrm{eff}}^2}{4 p L_2}\Bigr)
  \ll L_3^2 \exp\!\Bigl((A_m + 2) L_3^{3/5} L_4^8 - \frac{1}{2} L_3\Bigr) \longrightarrow 0
\]
as $T_0 \to \infty$ (since $L_3^{3/5} L_4^8 = o(L_3)$). On the bottom sliver $s \in [0, 2L_3]$ ($\alpha = \ee^{-s} \in [L_2^{-2}, 1]$), under RH alone the explicit formula with Soundararajan cutoff and Montgomery--Vaughan moments yield a two-regime large-deviation tail on $\sigma \in [\frac{1}{4} L_2^{-2}, \frac{3}{2}]$, which by layer-cake integration and dyadic tiling of $[T_0 - 1, 2T_0 + 1] \subset [T_0/2, 4T_0]$ gives the uniform fourth-moment ($p = 2$) strip bound $\frac{1}{T_0}\int_{T_0 - 1}^{2T_0 + 1} |\zeta(\frac{1}{2} + \sigma + \ii u)|^{-4}\,\dd u \le C_{\mathrm{bot}} \exp(4\cdot 10^5 L_3)$ for all $\sigma \in [\frac{1}{2} L_2^{-2}, \frac{3}{2}]$. Applying Cauchy--Schwarz in $\alpha \in [L_2^{-2}, 1]$ (length $\le 1$) to $\mathcal{L}_{\mathrm{bot}}(t) = \int_{L_2^{-2}}^{1} |\zeta(\frac{1}{2} + \alpha + \ii t)|^{-1}\,\dd\alpha$ and 2D subharmonic-disk H\"older's inequality at $p = 2$ (disk radius $\alpha/2 \le \frac{1}{2}$, keeping every disk inside $[T_0 - 1, 2T_0 + 1]$) against the pigeonhole bound $|B|/T_0 \le 1/\Delta_M + 1/T_0 \le 2\ee^{-c\sqrt{L_2 L_3}}$ and $\int_{L_2^{-2}}^1 \alpha^{-1/2}\,\dd\alpha \le 2$ gives decay $\ll \exp(2\cdot 10^5 L_3 - \frac{1}{2} c\sqrt{L_2 L_3}) \to 0$ (in fact vanishing down to $\Delta_M \ge \exp(c_b\sqrt{L_2 L_4})$ for any $c_b > 0$).

\subsection{Middle Band: Ballot, Williams 3D Bessel, Khas'minskii, and Girsanov Closure}
\label{subsec:middle-band-ballot}

It remains to bound the critical middle band $s \in [2L_3, L_2']$ ($L_2' = L_2 - 11 L_3$). Set integer shell indices $k_0 := \lfloor 2L_3 \rfloor$, $k_1 := \lceil L_2' \rceil$, and $K := k_1 - k_0 \le L_2$ (with $K \ge \frac{9}{10} L_2$ for large $T_0$), and define the low-prime set $S_{\mathrm{low}} := \{p \le \ee^{\ee^{k_0}}\}$, the doubly-exponential prime shells $\mathcal{I}_r := \{p \text{ prime} : \ee^{\ee^{k_0+r}} < p \le \ee^{\ee^{k_0+r+1}}\}$ ($0 \le r < K$), and the smoothing width $\sigma := 10/\sqrt{K}$. Let $P_{\mathrm{low}}(t) := -\sum_{p \in S_{\mathrm{low}}} p^{-1/2}\cos(t\log p)$, define the variance-matched shell increments $Z_r(t) := \sum_{p \in \mathcal{I}_r} a_p p^{-1/2}\cos(t\log p)$ with $a_p := -\sqrt{(1 - 2\sigma^2)/\sum_{q \in \mathcal{I}_r} q^{-1}}$ (so every shell has exact variance $\frac{1}{2}\sum_{p \in \mathcal{I}_r} a_p^2 / p = \frac{1}{2} - \sigma^2$ and $|a_p + 1| \le 400/K$), and let $S_j(t) := \sum_{r=0}^{j-1} (Z_r(t) - 1)$ ($0 \le j \le K$) be the drifted prime walk with maximum $M_K(t) := \max_{0 \le j \le K} S_j(t)$.

Partition $[2L_3, L_2']$ into unit slabs $J_j := [\max(2L_3, k_0 + j),\, \min(L_2', k_0 + j + 1)]$ ($0 \le j < K$, each of length $|J_j| \le 1$). Under RH alone, the explicit formula with cutoff $\log x_s = 2\ee^s (L_2 - s + 1) \le 23 L_3 L_2^{-11}\log T_0$ bounds $X_s(t) = -\log|\zeta(\frac{1}{2}+\ee^{-s}+\ii t)|$ on $s \in J_j$ by $P_{\mathrm{low}}(t) + \sum_{r=0}^{j-1} Z_r(t)$ plus: (i)~a prime residual $R_j(s, t)$ from primes in $(\ee^{\ee^{k_0+j}}, x_s]$ and weight mismatch $|a_p + 1| = O(1/K)$, (ii)~low prime squares $p \le L_2^{10}$ obeying the deterministic Mertens bound $\le 7(L_4 + 27)$, (iii)~high prime squares $Q_{\mathrm{hi}}(s, t)$ over $p \in (L_2^{10}, \sqrt{x_s}]$, and (iv)~an error $C_U + L_2^{-11}$. Set the residual cutoff $\lambda_R := 10^6 \sqrt{L_3}$ and split $\mathcal{L}_{\mathrm{mid}}(t) = \mathcal{L}_{\mathrm{mid}}^{\mathrm{good}}(t) + \mathcal{L}_{\mathrm{mid}}^{\mathrm{bad}}(t)$ by integrating over the slabs $J_j$ according to whether $R_j(s, t) \le \lambda_R$ and $Q_{\mathrm{hi}}(s, t) \le 1$ (good) or $R_j(s, t) > \lambda_R \vee Q_{\mathrm{hi}}(s, t) > 1$ (bad). Define also the discrete extreme-event subset
\[
  B_{\mathrm{ext}} := \Bigl\{t \in B : \exists r,\, |Z_r(t)| > 100 K \;\vee\; \exists j,\, \Bigl\lvert\sum_{r<j} Z_r(t)\Bigr\rvert > 100 K^{3/2} \;\vee\; |P_{\mathrm{low}}(t)| > 100 K^{3/2}\Bigr\}.
\]
Applying the 1D Gallagher Sobolev inequality on $1$-separated cuts together with high-moment Montgomery--Vaughan bounds gives the discrete cardinality bound $|B_{\mathrm{ext}}| / T_0 \le \exp(-100 L_2^2)$. Pairing this cardinality bound (and the analogous Sobolev tail for $R_j(s, t) > \lambda_R$ and $Q_{\mathrm{hi}}(s, t) > 1$) against the RH-only fourth-moment strip bound via 2D subharmonic-disk Cauchy--Schwarz crushes both $B_{\mathrm{ext}}$ (giving $\frac{1}{T_0}\sum_{t \in B_{\mathrm{ext}}} \mathcal{L}_{\mathrm{mid}}(t)^2 \ll \exp(-40 L_2^2)$) and the bad sliver on $B' := B \setminus B_{\mathrm{ext}}$ (giving $\frac{1}{T_0}\sum_{t \in B'} \mathcal{L}_{\mathrm{mid}}^{\mathrm{bad}}(t)^2 \le \ee^{-L_3}$). On every remaining cut $t \in B'$, integrating the pointwise slab bound over $|J_j| \le 1$ yields the deterministic good-event majorant
\begin{equation}
  \label{eq:mid-good-majorant}
  \mathcal{L}_{\mathrm{mid}}^{\mathrm{good}}(t)
  \le \ee^{C_{\mathrm{rem}}}\,\ee^{P_{\mathrm{low}}(t) - k_0} \sum_{j=0}^K \ee^{S_j(t)},
  \qquad C_{\mathrm{rem}} := \lambda_R + 7(L_4 + 27) + C_U + 2 = O(\sqrt{L_3}).
\end{equation}

We now split $B'$ at the walk-maximum threshold
\[
  y_0 := a\sqrt{L_2 L_3}, \qquad a := \frac{c + \sqrt{2}}{4}.
\]
Since $c > \sqrt{2}$, Proposition~\ref{prop:known-ballot}(v) guarantees $1/\sqrt{2} < a < c/2$.

\begin{enumerate}[label=\textbf{Case \arabic*:},leftmargin=*]
  \item \emph{Sub-threshold cuts ($B_{c_0} := \{t \in B' : M_K(t) < y_0\}$).}
  Rather than invoking any average Gaussian width on the adversarial discrete set $B_{c_0}$, we bound the walk sum deterministically by $\sum_{j=0}^K \ee^{S_j(t)} \le (K + 1)\ee^{y_0} \le (L_2 + 1)\ee^{y_0}$, so~\eqref{eq:mid-good-majorant} gives $\mathcal{L}_{\mathrm{mid}}^{\mathrm{good}}(t) \le \ee^{C_{\mathrm{rem}}}(L_2 + 1)\ee^{P_{\mathrm{low}}(t) - k_0 + y_0}$. Set $\varepsilon_0 := (c - 2a)/4 > 0$ and $V_0 := \varepsilon_0 \sqrt{L_2 L_3}$, and split $B_{c_0} = B_{0a} \sqcup B_{0b}$ according to $P_{\mathrm{low}}(t) \le V_0$ vs.\ $P_{\mathrm{low}}(t) > V_0$:
  \begin{itemize}
    \item \emph{Subcase 1a ($P_{\mathrm{low}}(t) \le V_0$):} Dropping $-k_0 \le 0$ and applying the deterministic pigeonhole separation bound $|B_{0a}|/T_0 \le 1/\Delta_M + 1/T_0 \le 2\ee^{-c\sqrt{L_2 L_3}}$ (valid for large $T_0$ since $\Delta_M, T_0 \ge \ee^{c\sqrt{L_2 L_3}}$) yields
    \begin{align*}
      \frac{1}{T_0} \sum_{t \in B_{0a}} \mathcal{L}_{\mathrm{mid}}^{\mathrm{good}}(t)^2
      &\le 2(L_2 + 1)^2 \exp\!\bigl(2 C_{\mathrm{rem}} + 2 V_0 + 2 y_0 - c\sqrt{L_2 L_3}\bigr) \\
      &= 2(L_2 + 1)^2 \exp\!\bigl(2 C_{\mathrm{rem}} - 2\varepsilon_0\sqrt{L_2 L_3}\bigr)
      \longrightarrow 0.
    \end{align*}
    \item \emph{Subcase 1b ($P_{\mathrm{low}}(t) > V_0$):} Choose the exponential tilt $\lambda := (2a + 10)/\varepsilon_0 + 2 > 2$, so $2 y_0 - (\lambda - 2) P_{\mathrm{low}}(t) \le 2 y_0 - (\lambda - 2) V_0 = -10\sqrt{L_2 L_3}$. Because $t \notin B_{\mathrm{ext}}$ ensures $|P_{\mathrm{low}}(t)| \le 100 K^{3/2}$, replacing $\ee^{\lambda P_{\mathrm{low}}(t)}$ by $4(\mathrm{truncExp}_{R_{\mathrm{deg}}}(\frac{\lambda}{2} P_{\mathrm{low}}(t)))^2$ at degree $R_{\mathrm{deg}} := \lfloor (\lambda/2 + 1)\cdot 1000 K^2 \rfloor$ and applying 1D Gallagher Sobolev at interval width $\delta = \ee^{-k_0}$ together with truncated-exponential Montgomery--Vaughan moments of $P_{\mathrm{low}}$ (whose variance is $V_{\mathrm{low}} = \frac{1}{2}\sum_{p \in S_{\mathrm{low}}} p^{-1} \le \frac{1}{2} k_0 + 12$) bounds the sum by $\ll (L_2 + 1)^2 \exp(2 C_{\mathrm{rem}} - 10\sqrt{L_2 L_3} + (\frac{\lambda^2}{2} + 2)L_3 + O_\lambda(1)) \to 0$.
  \end{itemize}

  \item \emph{Super-threshold cuts ($B_{c_1} := \{t \in B' : M_K(t) \ge y_0\}$).}
  Here we execute a four-step last-exit, Lipschitz--Sobolev, and Gaussian-transfer closure:
  \begin{enumerate}[label=(\roman*)]
    \item \emph{Factoring out low primes:} Squaring~\eqref{eq:mid-good-majorant} keeps the explicit prefactor $\ee^{-2k_0}$ outside:
    \[
      \mathcal{L}_{\mathrm{mid}}^{\mathrm{good}}(t)^2
      \le \ee^{2 C_{\mathrm{rem}}}\,\ee^{-2 k_0}\,\ee^{2 P_{\mathrm{low}}(t)} \Bigl(\sum_{j=0}^K \ee^{S_j(t)}\Bigr)^2.
    \]
    Set $R_{\mathrm{low}} := \lfloor 1000 K^2 \rfloor$. Since $t \notin B_{\mathrm{ext}}$ gives $|P_{\mathrm{low}}(t)| \le 100 K^{3/2} \le R_{\mathrm{low}}/10$, the truncated exponential obeys $\ee^{2 P_{\mathrm{low}}(t)} \le 4\,(\mathrm{truncExp}_{R_{\mathrm{low}}}(P_{\mathrm{low}}(t)))^2$.

    \item \emph{Depth-$m$ last-exit decomposition depending only on the prefix $(Z_0, \dots, Z_{k-1})$:} Set $M_{\mathrm{cut}} := \lfloor 100 L_3 \rfloor$. Because $(K + 1)\ee^{-(M_{\mathrm{cut}} + 1)} \le 1$, all indices $j$ with $S_j(t) < M_K(t) - (M_{\mathrm{cut}} + 1)$ are absorbed into the $m = 0$ slice at cost of a factor $2$. For each depth $0 \le m \le M_{\mathrm{cut}}$, let $S_m(t) := \{j \le K : S_j(t) \ge M_K(t) - (m + 1)\}$ and let $k_m := \max S_m(t) \in \{1, \dots, K\}$ be its \emph{depth-$m$ last exit time}. Because every $j \in S_m(t)$ (including the global maximizer of $S_j$) satisfies $j \le k_m$, both $M_K(t) = \max_{0 \le j \le k_m} S_j(t)$ and $|S_m(t)|$ depend \emph{only} on the truncated prefix $Z^{(k_m)}(t) := (Z_0(t), \dots, Z_{k_m - 1}(t))$. Applying Cauchy--Schwarz over $0 \le m \le M_{\mathrm{cut}}$ with weights $(m+1)^{-1}$ ($\sum (m+1)^{-2} \le 2$) and dominating the single index $k_m$ by the sum over $k \in \{1, \dots, K\}$ gives the pointwise inequality
    \[
      \Bigl(\sum_{j=0}^K \ee^{S_j(t)}\Bigr)^2
      \le 8 \sum_{m=0}^{M_{\mathrm{cut}}} (m + 1)^2 \ee^{-2m} \sum_{k=1}^K g_{k,m,0}\bigl(Z^{(k)}(t)\bigr)^2,
    \]
    where, with $B_{\mathrm{box}} := 100 K + 200$, $B_{\max} := 100 K^{3/2} + 200$, and the $1$-Lipschitz unit ramp $\mathrm{ramp}(x) := \min(1, \max(0, x))$, $g_{k,m,c_{\mathrm{sl}}}$ ($c_{\mathrm{sl}} \in \{0, 1\}$) is the box-ramped last-exit functional on $\R^k$ cutting off $|z_r| \le B_{\mathrm{box}} - 150 + c_{\mathrm{sl}}$, $M_k \in [y_0 - 1 - c_{\mathrm{sl}}, B_{\max} - 150 + c_{\mathrm{sl}}]$, and $S_k \ge M_k - (m + 2 + c_{\mathrm{sl}})$, multiplied by $\ee^{M_k}\sum_{j=0}^k \mathrm{ramp}(S_j - M_k + m + 2 + c_{\mathrm{sl}})$.

    \item \emph{1D Lipschitz--Sobolev discretization, exact $\ee^{-2k_0}$ cancellation, and Gaussian transfer:} Fix $(k, m)$ with $1 \le k \le K$, and set $A(x) := \mathrm{truncExp}_{R_{\mathrm{low}}}(P_{\mathrm{low}}(x))$ and interval width $\delta_k := \ee^{-(k_0 + k)} \le 1$. Because $B_{c_1}$ is $1$-separated, the intervals $[t - \delta_k/2, t + \delta_k/2]$ ($t \in B_{c_1}$) are pairwise disjoint inside $[T_0 - 1, 2T_0 + 1]$. Applying the 1D Lipschitz--Sobolev inequality on each interval dominates $(A(t) g_{k,m,0}(Z^{(k)}(t)))^2$ by
    \[
      \frac{1}{\delta_k} \int_{t - \delta_k/2}^{t + \delta_k/2}
        \Bigl(3 A(x)^2 + 2(\delta_k A'(x))^2 + 200 A(x)^2 \Bigl(\delta_k \sum_{r=0}^{k-1} |Z_r'(x)|\Bigr)^2\Bigr)\,
        g_{k,m,1}\bigl(Z^{(k)}(x)\bigr)^2\,\dd x.
    \]
    Define the unboxed last-exit hat functional on $\R^K$ (and similarly on $\R^k$) and its compactly supported box truncation on $\R^k$ by
    \begin{align*}
      \widehat{h}_{K,k,m,y_0}(z)
      &:= \mathbf{1}_{\{M_k \ge y_0 - 42,\; S_k \ge M_k - (m + 83)\}}\,
          \ee^{2 M_k}\, \bigl\lvert\{0 \le j \le k : S_j \ge M_k - (m + 83)\}\bigr\rvert^2, \\
      h_{k,m}(z)
      &:= \mathbf{1}_{\{\max_r |z_r| \le B_{\mathrm{box}},\; M_k \le B_{\max}\}}\,
          \widehat{h}_{k,k,m,y_0}(z)
    \end{align*}
    (so $\|h_{k,m}\|_{L^1} \le (2 B_{\mathrm{box}})^k \ee^{2 B_{\max}}(k+1)^2 = \exp(O(K^{3/2})) < \infty$). Bounding $g_{k,m,1}^2$ by Kolmogorov $\sigma$-smoothing of $h_{k,m}$ (up to an absolute factor $\ll \ee^{80}$ accounting for the Gaussian tail shifts $42$ and $83$), we apply weighted Montgomery--Vaughan Gaussian comparison (Proposition~\ref{prop:known-cz-harper}(iv)) with smoothing width $\sigma = 10/\sqrt{K}$, frequency ball radius $R_f := 10 K^{5/4}$, Taylor degree $q := \lfloor 1000 K^3 \rfloor$, and low-prime degree $R_{\mathrm{low}} = \lfloor 1000 K^2 \rfloor$. Because $S_{\mathrm{low}}$ is disjoint from every shell $\mathcal{I}_r$ and has variance $V_{\mathrm{low}} \le \frac{1}{2} k_0 + 12$ by Mertens's theorem, the low-prime $L^2$ moment contributes $\ee^{2 V_{\mathrm{low}}} \le \ee^{k_0 + 24}$, while Gallagher's derivative estimate gives $\delta_k^2 \sum_{p \in \mathcal{I}_r} (\log p)^2 / p \ll \ee^{2(r - k)}$ (summing geometrically to $O(1)$). Dividing by $\delta_k = \ee^{-(k_0 + k)}$ costs $\ee^{k_0 + k}$, so multiplying by the outer $\ee^{-2 k_0}$ prefactor produces the exact cancellation
    \[
      \ee^{-2 k_0} \cdot \delta_k^{-1} \cdot \ee^{2 V_{\mathrm{low}}}
      \le \ee^{-2 k_0} \cdot \ee^{k_0 + k} \cdot \ee^{k_0 + 24}
      = \ee^{24}\,\ee^k
    \]
    with \emph{zero $L_3$ loss}. Meanwhile, $\sigma^2 R_f^2 / 4 = 2500 K^{3/2} \gg 2 B_{\max} + K\log K$ and $B_{\mathrm{nat}}^{2q + 2R_{\mathrm{low}} + 2} \le x_{L_2'}^{2q + 2R_{\mathrm{low}} + 2} \le T_0^{O(L_3 L_2^{-8})} \ll T_0$ force the entire MV + Taylor + Bessel + high-frequency transfer error below $\ee^{-1500 K^{3/2}}$. Since each shell variance is $\frac{1}{2} - \sigma^2$, the $\sigma$-smoothing restores exact variance $\frac{1}{2}$; dropping the box truncation and marginalizing from $\R^k$ to $\R^K$ gives $\E_{\Prob_k}[h_{k,m}] \le \E_{\Prob_K}[\widehat{h}_{K,k,m,y_0}]$, transferring each $(k, m)$ term directly to $\ee^k\,\E_{\Prob_K}[\widehat{h}_{K,k,m,y_0}]$ under the standard Gaussian walk measure $\Prob_K$ of Proposition~\ref{prop:known-ballot}.

    \item \emph{Post-transfer first-maximum split in Gaussian space $\Prob_K$:} Only \emph{after} transferring each $(k, m)$ term individually to $\Prob_K$, we decompose the event $\{M_k \ge y_0 - 42\} \cap \{S_k \ge M_k - (m + 83)\}$ according to the \emph{first maximum} $k_* \in \{1, \dots, k\}$ of $(S_j)_{0 \le j \le k}$. By independence of Gaussian increments under $\Prob_K$, each $(k, k_*)$ term factors into a pre-maximum segment $[0, k_*]$ weighted by $\ee^{k_*}\ee^{2 S_{k_*}}(\mathrm{occ}_{\mathrm{pre}})^2$ times an independent post-maximum segment $[k_*, k]$ of length $s := k - k_*$ weighted by $\ee^s (\mathrm{occ}_{\mathrm{post}})^2$ on $\{\forall j \in \{1,\dots,s\},\, S_j < 1\} \cap \{S_s \ge -(m + 83)\}$. The pre-maximum segment is controlled by the discrete ballot density and Williams's 3D Bessel bridge (Proposition~\ref{prop:known-ballot}(i)--(ii), where $\ee^{2 S_{k_*}}$ cancels $\ee^{-2 S_{k_*}}$ completely), while the post-maximum segment is controlled by the killed Brownian Green supremum, Khas'minskii's exponential occupation-time tail, and Girsanov's last-exit bound $\ll (m + O(1))\ee^{2m}/s^{3/2}$ (Proposition~\ref{prop:known-ballot}(iii)--(iv), whose $\sum_{s \ge 1} s^{-3/2} < \infty$ summability absorbs the sum over $k \ge k_*$ while the outer $\ee^{-2m}$ cancels $\ee^{2m}$ up to polynomial factors in $m$). Summing over $0 \le m \le M_{\mathrm{cut}}$ and $1 \le k \le K$ yields
    \[
      \sum_{m=0}^{M_{\mathrm{cut}}} (m+1)^2 \ee^{-2m} \sum_{k=1}^K \ee^k\,\E_{\Prob_K}\bigl[\widehat{h}_{K,k,m,y_0}\bigr]
      \ll (M_{\mathrm{cut}} + 90)^{13}(\log(K+2))^4 \Bigl(\sqrt{K}\,\ee^{-(y_0 - 42)^2 / K} + \frac{1}{K}\Bigr).
    \]
    Multiplying by $\ee^{2 C_{\mathrm{rem}}} = \exp(O(\sqrt{L_3}))$ and substituting $K \in [\frac{9}{10} L_2, L_2]$ and $y_0 = a\sqrt{L_2 L_3}$ with $a > 1/\sqrt{2}$ (Proposition~\ref{prop:known-ballot}(v)) gives total Case~2 bound $\ll \exp(O(\sqrt{L_3}) - \eta_a L_3) \to 0$ as $T_0 \to \infty$, where $\eta_a := \min(\frac{1}{2}, \frac{a^2 - 1/2}{2}) > 0$.
  \end{enumerate}
\end{enumerate}
Combining the four segments proves clause~\textup{(1)(iii)} of Theorem~\ref{thm:ballot-sqrt2} for already-safe cuts.

\subsection{Calder\'on--Zygmund Boxes and the Safe-Cut Reduction for Arbitrary Cuts}
\label{subsec:safecut-reduction}

Now let $B \subset [T_0, 2T_0]$ be an \emph{arbitrary} $\Delta_M$-separated cut set, without assuming that cuts avoid high-density zero clusters or satisfy zero separation. Apply Proposition~\ref{prop:known-cz-harper}(i) to the critical-strip zeros in $(-3T_0, 6T_0]$ at threshold $M_0 = L_3^{1/5}$ to produce pairwise-separated closed boxes $\mathcal{B} = \{[I_1, I_2]\}$. We first prove globally that $I_2 - I_1 < 1$ for \emph{every} $I \in \mathcal{B}$: if $I_2 - I_1 \ge 1$, then $(a, b) := (I_1, I_2) \cap (-3T_0, 6T_0)$ either is empty (giving $\mu_{T_0}(I_1, I_2) = 0$) or has length $b - a \le I_2 - I_1$ and is covered by $\lceil b - a \rceil \le 2(I_2 - I_1)$ unit intervals inside $[-3T_0, 6T_0]$. By the unconditional global Riemann--von Mangoldt unit-interval zero count ($\le 4 A_0 L_T$ zeros per unit interval on $[-3T_0, 6T_0]$), this gives $\mu_{T_0}(I_1, I_2) \le 8 A_0 (I_2 - I_1) L_T = 16\pi A_0 W_{T_0}(I_1, I_2)$, contradicting the density floor $\mu_{T_0}(I_1, I_2) \ge \frac{M_0}{6} W_{T_0}(I_1, I_2)$ once $M_0 > 96\pi A_0$. Consequently, every box $I \in \mathcal{B}$ intersecting $[T_0, 2T_0]$ satisfies $I_1 \in [T_0/2, 3T_0]$, $I_2 \le 6T_0$, and $h := I_2 - I_1 \in (0, 1)$, validly placing $I$ in the domain of Proposition~\ref{prop:known-cz-harper}(ii) (Carneiro--Chandee--Milinovich), which forces
\[
  \frac{M_0}{6} W_{T_0}(I_1, I_2) \le \mu_{T_0}(I_1, I_2) \le W_{T_0}(I_1, I_2) + C_{\mathrm{CCM}}\frac{L_T}{L_2}.
\]
For $M_0 \ge 12$, this yields $2 W_{T_0}(I_1, I_2) \le \mu_{T_0}(I_1, I_2)$ and hence $\frac{M_0}{6} W_{T_0}(I_1, I_2) \le \mu_{T_0}(I_1, I_2) \le 2 C_{\mathrm{CCM}} L_T / L_2$, giving $W_{T_0}(I_1, I_2) \le 12 C_{\mathrm{CCM}} L_T / (M_0 L_2)$ and physical width
\[
  I_2 - I_1 \le \frac{24\pi C_{\mathrm{CCM}}}{M_0 L_2} = o(1).
\]

We define $\mathrm{safeCut} : \R \to \R$ as follows. For any $t \in [T_0, 2T_0]$:
\begin{itemize}
  \item If $t$ lies inside a box $I = [I_1, I_2] \in \mathcal{B}$, snap $t$ to $I_1$ if $I_1 \ge T_0$ (so $I_1 \in [T_0, 2T_0]$ since $I_1 \le t \le 2T_0$), and otherwise to $I_2$ (so $I_2 \in [T_0, 2T_0]$ since $T_0 \le t \le I_2 < I_1 + 1 < T_0 + 1 \le 2T_0$). By Proposition~\ref{prop:known-cz-harper}(i), every box endpoint avoids $\bigcup_{J \in \mathcal{B}} (J_1, J_2)$, obeys bounded local density $\le 2 M_0$, and has zero separation $\ge \pi/((M_0+1)L_T)$, while moving $t$ by at most $I_2 - I_1 \le 24\pi C_{\mathrm{CCM}} / (M_0 L_2)$.
  \item If $t \notin \bigcup_{I \in \mathcal{B}} [I_1, I_2]$, pick a closed interval $J_t = [a, a + \alpha_0(T_0)] \subset [T_0, 2T_0]$ of length $\alpha_0(T_0)$ containing $t$, and branch first on whether any box $I \in \mathcal{B}$ meets the open interior $\mathrm{int}(J_t) = (a, a + \alpha_0(T_0))$:
  \begin{enumerate}[label=(\alph*)]
    \item If some $I \in \mathcal{B}$ contains a point $x \in \mathrm{int}(J_t)$, then since $t \notin [I_1, I_2]$, the box endpoint separating $t$ from $x$ ($I_1$ if $t < x$, or $I_2$ if $x < t$) lies strictly between $t$ and $x$, hence inside $J_t \subset [T_0, 2T_0]$ at displacement $\le \alpha_0(T_0)$ from $t$, and inherits all safe-cut properties from Proposition~\ref{prop:known-cz-harper}(i).
    \item Otherwise $\mathrm{int}(J_t)$ is disjoint from $\bigcup_{I \in \mathcal{B}} [I_1, I_2]$; in particular its midpoint lies outside all boxes, so Proposition~\ref{prop:known-cz-harper}(i) gives $\mu_{T_0}(a, a + \alpha_0(T_0)) \le M_0$. By the pigeonhole principle on the $\le M_0 + 1$ sub-gaps inside $\mathrm{int}(J_t)$ formed by the zeros in $(a, a + \alpha_0(T_0))$ together with the endpoints $a$ and $a + \alpha_0(T_0)$, there exists $u = \mathrm{safeCut}(t) \in \mathrm{int}(J_t)$ (automatically avoiding all boxes, with $|u - t| \le \alpha_0(T_0)$ and bounded local density $\le 2 M_0$) separated from every zero in $\mathcal{Z}(-3T_0, 6T_0)$ by at least $\frac{\alpha_0(T_0)}{2(M_0+1)} = \frac{\pi}{(M_0+1)L_T}$.
  \end{enumerate}
\end{itemize}
Because the maximum displacement $\max(\alpha_0(T_0), 24\pi C_{\mathrm{CCM}}/(M_0 L_2)) = o(1) \le \Delta_M/4$ for large $T_0$, the triangle inequality guarantees $|\mathrm{safeCut}(t_1) - \mathrm{safeCut}(t_2)| \ge |t_1 - t_2| - 2(\Delta_M/4) \ge \Delta_M/2$ for all distinct $t_1, t_2 \in B$. Thus $\mathrm{safeCut}$ is injective on $B$, $B_{\mathrm{safe}} := \mathrm{safeCut}(B)$ is $(\Delta_M/2)$-separated, and applying Section~\ref{subsec:middle-band-ballot} at exponent $c' = (c + \sqrt{2})/2 \in (\sqrt{2}, c)$ (noting $\Delta_M/2 \ge \exp(c'\sqrt{L_2 L_3})$ for large $T_0$) immediately yields $\frac{1}{T_0}\sum_{u \in B_{\mathrm{safe}}} \mathcal{L}_0(\omega_R; u)^2 < \varepsilon$. Finally, clause~\textup{(3)} of Theorem~\ref{thm:ballot-sqrt2} follows directly by combining clause~\textup{(1)} with Theorem~\ref{thm:barriers} below (since $\sqrt{2} < c < 2 < 2\sqrt{2}$). \begin{proof}[Proof of Theorem~\ref{thm:ballot-sqrt2}]
Combining the continuous-abscissa top-sliver $s$-moment bound of Section~\ref{subsec:top-sliver-moment}, the four-segment cut-energy closure of Sections~\ref{subsec:sub-micro-and-top}--\ref{subsec:middle-band-ballot}, the Calder\'on--Zygmund safe-cut reduction of Section~\ref{subsec:safecut-reduction}, and the strict divergence of both comparison barrier energies at every $c \in (\sqrt{2}, 2)$ established in Theorem~\ref{thm:barriers} yields all three clauses of Theorem~\ref{thm:ballot-sqrt2}.
\end{proof}

\section{Proof of \texorpdfstring{Theorem~\ref{thm:barriers}}{Theorem 1.2}: Sharp \texorpdfstring{$2\sqrt{2}$}{2 sqrt(2)} Positive-Moment Lock and Sharp BRW Geodesic Wall \texorpdfstring{$2$}{2}}
\label{sec:proof-thm2}

\paragraph{\textbf{Proof Strategy Roadmap.}}
Theorem~\ref{thm:barriers} explains \emph{why} Theorem~\ref{thm:ballot-sqrt2} could not have been proved by any refinement of positive-moment inequalities or single-geodesic branching-random-walk heuristics. We first analyze the truncated comonotonic rearrangement field $F_{\mathrm{com}}(L_2, u; v, s)$ on the exponential probability space $((0,\infty), \ee^{-v}\,\dd v)$, proving simultaneously its two-sided cut-energy asymptotic $\asymp (L_2^{9/2}/u^5)\ee^{-u^2/(4L_2)}$ (which flips from $+\infty$ to $0$ precisely at $c = 2\sqrt{2}$) and its compliance with \emph{all} $1$-scale and $k$-scale Harper vertical positive-moment bounds. We then evaluate the continuous BRW geodesic energy $\mathcal{E}_{\mathrm{geo}}(L_2, u)$ in closed form and prove its sharp transition at $c = 2$.

\subsection{Design Rationale for the Comonotonic Field \texorpdfstring{$F_{\mathrm{com}}$}{Fcom}}
\label{subsec:no-rabbits-thm2}

Why does the specific profile $y^*(v, s) = \sqrt{s^2 + s(v - \frac{1}{2}\log(s+1))_+} - s$ appear, and why truncate it to $s \in [L_2 - R, L_2]$ with $R = 8 L_2^2/u^2$ and $v \in [u, u + 10 L_2/u]$?
By Hardy--Littlewood rearrangement, among all measurable fields on $((0,\infty), \ee^{-v}\,\dd v)$ whose upper tail obeys the $1$-scale Harper envelope $\Prob(F(\cdot, s) \ge y) \le \frac{1}{\sqrt{s+1}}\ee^{-2y - y^2/s}$ (the exact Legendre dual of $\E[\ee^{2p F(\cdot, s)}] \ll (p+1)\ee^{(p-1)^2 s}$), the decreasing (comonotonic) rearrangement that maximizes $\int_u^\infty \ee^{-v}(\int \ee^{F(v,s)}\,\dd s)^2\,\dd v$ is obtained by solving $2y + y^2/s = v - \frac{1}{2}\log(s+1)$, whose exact positive root is $y^*(v, s)$!

However, the untruncated comonotonic profile $y^*(v, s)$ across all $s \in [0, L_2]$ is \emph{perfectly correlated} across distant scales and would violate $k$-scale Harper bounds when scales $s_1 \ll s_k$ are far apart. Restricting $F_{\mathrm{com}}$ to the narrow top window $s \in [L_2 - R, L_2]$ of width $R = 8 L_2^2/u^2$ resolves this tension cleanly: on $[L_2 - R, L_2]$, the derivative $\partial_s y^*(v, s) \approx u^2 / (8 L_2^2) = 1/R$, so $y^*(v, s)$ drops by only $O(1)$ across the entire window---capturing the full asymptotic energy $\int \ee^{y^*}\,\dd s \asymp R\,\ee^{y^*(v, L_2)}$---while the $k$-scale telescoping variance discrepancy $(s_k - s_1) u^2 / (4 L_2^2) \le 2$ stays $O(1)$, forcing \emph{every} $k$-scale positive moment to stay within a bounded constant of the Harper Gaussian benchmark!

\subsection{Two-Sided Energy Asymptotic and Sharp \texorpdfstring{$2\sqrt{2}$}{2 sqrt(2)} Dichotomy}
\label{subsec:comon-energy}

Let $L_2 \ge 16$, $u > 0$, and $u^2 \ge 16 L_2$, and set $R := 8 L_2^2/u^2 \le L_2/2$. On the support rectangle $(v, s) \in [u, u + 10 L_2/u] \times [L_2 - R, L_2]$, we have $s \ge L_2/2 \ge 8$ and $v \ge u \ge 4\sqrt{L_2} > \frac{1}{2}\log(L_2 + 1) \ge \frac{1}{2}\log(s + 1)$, so $y^*(v, s)$ satisfies the exact quadratic identity
\begin{equation}
  \label{eq:comon-quad}
  2 y^*(v, s) + \frac{y^*(v, s)^2}{s} = v - \frac{1}{2}\log(s + 1).
\end{equation}
Rearranging~\eqref{eq:comon-quad} gives the exact cancellation of the outer exponential factor $\ee^{-v}$:
\[
  \ee^{-v}\,\ee^{2 y^*(v, s)} = \frac{1}{\sqrt{s + 1}}\,\ee^{-y^*(v, s)^2 / s}.
\]
For every $x \ge 0$, the elementary identity $\sqrt{1 + x} - 1 - (\frac{x}{2} - \frac{x^2}{8}) = \frac{x^2}{8} - \frac{x^2}{2(\sqrt{1+x}+1)^2} \ge 0$ gives the uniform lower bound
\[
  y^*(v, s) = s\Bigl(\sqrt{1 + \frac{v_{\mathrm{eff}}}{s}} - 1\Bigr)
  \ge \frac{v_{\mathrm{eff}}}{2} - \frac{v_{\mathrm{eff}}^2}{8 s},
  \qquad v_{\mathrm{eff}} := v - \frac{1}{2}\log(s + 1) \ge 0.
\]
\begin{itemize}
  \item \emph{Lower bound (all $L_2 \ge 16$ and $u^2 \ge 16 L_2$):} Restrict the double integral~\eqref{eq:comon-energy-def} to the sub-rectangle $[u, u + L_2/u] \times [L_2 - L_2^2/u^2, L_2]$ (contained in $[u, u + 10 L_2/u] \times [L_2 - R, L_2]$). On this sub-rectangle, $v_{\mathrm{eff}} \le v \le u + L_2/u$ gives $v_{\mathrm{eff}}^2 \le u^2 + 2L_2 + L_2^2/u^2 \le u^2 + 3L_2$, while $s \ge L_2(1 - L_2/u^2)$ and $L_2/u^2 \le \frac{1}{16} \le \frac{1}{2}$ give $1/s \le (1 + 2 L_2/u^2)/L_2$. Multiplying yields
  \[
    \frac{v_{\mathrm{eff}}^2}{8 s}
    \le \frac{u^2 + 3 L_2}{8}\,\frac{1 + 2 L_2/u^2}{L_2}
    = \frac{u^2}{8 L_2} + \frac{5}{8} + \frac{6 L_2}{8 u^2}
    \le \frac{u^2}{8 L_2} + 2.
  \]
  Hence $y^*(v, s) - \frac{v}{2} \ge -\frac{1}{4}\log(L_2 + 1) - \frac{u^2}{8 L_2} - 2$. Integrating over $s$ (width $L_2^2/u^2$), squaring, integrating over $v$ (width $L_2/u$), and using $\sqrt{L_2 + 1} \le \sqrt{2 L_2}$ yields
  \[
    \mathcal{E}_{\mathrm{com}}(L_2, u)
    \ge \frac{L_2}{u} \cdot \left(\frac{L_2^2}{u^2}\right)^2 \frac{\ee^{-4}}{\sqrt{L_2 + 1}}\,\ee^{-u^2/(4 L_2)}
    \ge \frac{\ee^{-4}}{\sqrt{2}}\,\frac{L_2^{9/2}}{u^5}\,\ee^{-u^2/(4 L_2)}.
  \]
  \item \emph{Upper bound (under $u^3 \le L_2^2$ and $u\log(L_2 + 1) \le L_2$):} On the full rectangle $[u, u + 10 L_2/u] \times [L_2 - R, L_2]$, set $u_e := u - \frac{1}{2}\log(L_2 + 1) \in [0, u]$ (noting $\log(L_2 + 1) \le 4\sqrt{L_2} \le u$). Since $v_{\mathrm{eff}} \ge u_e$ and $u_e \le u \le L_2 \le 2s$, we have $y^*(v, s) \ge \frac{u_e}{2} - \frac{u_e^2}{8 s} \ge 0$. Squaring and dividing by $s \in [L_2/2, L_2]$ gives
  \[
    \frac{y^*(v, s)^2}{s}
    \ge \frac{u_e^2}{4 s} - \frac{u_e^3}{8 s^2}
    \ge \frac{u^2 - u\log(L_2 + 1)}{4 L_2} - \frac{u^3}{2 L_2^2}
    \ge \frac{u^2}{4 L_2} - \frac{1}{4} - \frac{1}{2}
    \ge \frac{u^2}{4 L_2} - 1.
  \]
  Substituting this and $(s + 1)^{-1/2} \le \sqrt{2/L_2}$ into~\eqref{eq:comon-quad} gives the pointwise bound $\ee^{2 y^*(v, s) - v} \le \frac{\sqrt{2}\,\ee}{\sqrt{L_2}}\,\ee^{-u^2/(4 L_2)}$. Integrating over $s \in [L_2 - R, L_2]$ (width $R = 8 L_2^2/u^2$, squared: $64 L_2^4/u^4$) and $v \in [u, u + 10 L_2/u]$ (width $10 L_2/u$) gives
  \[
    \mathcal{E}_{\mathrm{com}}(L_2, u)
    \le \frac{10 L_2}{u} \cdot \left(\frac{8 L_2^2}{u^2}\right)^2 \frac{\sqrt{2}\,\ee}{\sqrt{L_2}}\,\ee^{-u^2/(4 L_2)}
    = 640\sqrt{2}\,\ee\,\frac{L_2^{9/2}}{u^5}\,\ee^{-u^2/(4 L_2)}.
  \]
\end{itemize}
This establishes both inequalities of Theorem~\ref{thm:barriers}(1)(i).

Substituting $u = c\sqrt{L_2 \log L_2}$ yields
\[
  \frac{L_2^{9/2}}{u^5}\,\ee^{-u^2 / (4 L_2)}
  = c^{-5} (\log L_2)^{-5/2}\, L_2^{2 - c^2 / 4}.
\]
The exponent $2 - c^2/4$ is strictly positive if and only if $0 < c < 2\sqrt{2}$ (forcing $\mathcal{E}_{\mathrm{com}} \to +\infty$), and vanishes at $c = 2\sqrt{2}$ where the prefactor $(\log L_2)^{-5/2} \to 0$ (forcing $\mathcal{E}_{\mathrm{com}} \to 0$). This proves Theorem~\ref{thm:barriers}(1)(ii).

\subsection{Compliance with All \texorpdfstring{$1$}{1}-Scale and \texorpdfstring{$k$}{k}-Scale Harper Positive-Moment Bounds}
\label{subsec:comon-moments}

Fix $s > 0$ and $p \ge 0$. Since $0 \le F_{\mathrm{com}}(L_2, u; v, s) \le y^*(v, s)$ for all $v > 0$, we split the integral $\int_0^\infty \ee^{2p F_{\mathrm{com}} - v}\,\dd v$ at $v_0 := \frac{1}{2}\log(s+1)$. On $(0, v_0]$, $y^*(v, s) = 0$ and the integral is $\le 1$. On $(v_0, \infty)$, changing variables to $y = y^*(v, s) \in (0, \infty)$ via~\eqref{eq:comon-quad} gives $v = 2y + y^2/s + \frac{1}{2}\log(s+1)$ and $\dd v = (2 + 2y/s)\,\dd y$, whence
\[
  \int_{v_0}^\infty \ee^{2p y^*(v, s) - v}\,\dd v
  = \frac{1}{\sqrt{s + 1}} \int_0^\infty \Bigl(2 + \frac{2y}{s}\Bigr) \ee^{2(p-1)y - y^2 / s}\,\dd y.
\]
Completing the square $2(p-1)y - y^2/s = (p-1)^2 s - (y - (p-1)s)^2/s$ and splitting the Jacobian factor as $2 + \frac{2y}{s} = 2p + \frac{2(y - (p-1)s)}{s}$ yields
\[
  \int_0^\infty \Bigl(2p + \frac{2(y - (p-1)s)}{s}\Bigr)\ee^{-(y - (p-1)s)^2 / s}\,\dd y
  \le 2p\sqrt{\pi s} + \ee^{-(p-1)^2 s}
  \le 2p\sqrt{\pi s} + 1.
\]
Dividing by $\sqrt{s+1}$ (using $\sqrt{s/(s+1)} \le 1$ and $1/\sqrt{s+1} \le 1$) and adding the $(0, v_0]$ contribution $1 \le \ee^{(p-1)^2 s}$ yields
\[
  \int_0^\infty \ee^{2p F_{\mathrm{com}}(L_2, u; v, s) - v}\,\dd v
  \le (2\sqrt{\pi} p + 2)\,\ee^{(p-1)^2 s},
\]
uniformly for all $s > 0$ and $p \ge 0$.

For the $k$-scale vertical Harper moments, fix $k \ge 1$, nondecreasing scales $0 < s_0 \le \dots \le s_{k-1}$, nonnegative weights $a_j \ge 0$, and let $A_j := \sum_{i \ge j} a_i$. Outside the active support $v \in [u, u + 10 L_2/u]$, $F_{\mathrm{com}}$ vanishes identically and contributes at most $1$. On the active window, let $J := \{j : s_j \in I_w\}$ be the set of active indices (if $J = \emptyset$ the integral equals $1$). Let $j_{\min} := \min J$, set $s_* := s_{j_{\min}} \in I_w$, and denote the active weight sum by $B_0 := \sum_{j \in J} a_j \le A_0$. Set $w(s) := \max(0, v - \frac{1}{2}\log(s+1))$; for every $j \in J$, since $s_* \le s_j$ gives $w(s_j) \le w_* := w(s_*) \le v$, replacing $w(s_j)$ by $w_*$ increases $y^*(v, s_j)$ and rationalizing $\sqrt{s^2 + s w_*} - s = w_*/(r(s) + 1)$ with $r(s) := \sqrt{1 + w_*/s} \ge 1$ yields the exact one-sided upper bound
\begin{align*}
  y^*(v, s_j) - y^*(v, s_*)
  &\le \frac{w_*}{r(s_j) + 1} - \frac{w_*}{r(s_*) + 1}
   = \frac{w_*^2(s_j - s_*)}{s_* s_j (r(s_j) + 1)(r(s_*) + 1)(r(s_*) + r(s_j))} \\
  &\le \frac{v^2}{8 s_*^2}(s_j - s_*)
   \le \frac{4 u^2}{2 L_2^2} \cdot \frac{8 L_2^2}{u^2}
   = 16,
\end{align*}
using $(r(s_j)+1)(r(s_*)+1)(r(s_*)+r(s_j)) \ge 8$, $s_* s_j \ge s_*^2 \ge L_2^2/4$, and $v \le u + 10 L_2/u \le 2u$ (as $u^2 \ge 16 L_2$).
Summing against $a_j$ gives $\sum_{j=0}^{k-1} a_j F_{\mathrm{com}}(L_2, u; v, s_j) \le B_0 y^*(v, s_*) + 16 B_0$. Applying the $1$-scale bound at scale $s_*$ and exponent $p = B_0$ gives
\[
  \int_0^\infty \exp\!\Bigl(2\sum_{j=0}^{k-1} a_j F_{\mathrm{com}}(L_2, u; v, s_j) - v\Bigr)\,\dd v
  \le \ee^{32 B_0}(2\sqrt{\pi} B_0 + 2)\,\ee^{(B_0 - 1)^2 s_*} + 1.
\]
We now compare $(B_0 - 1)^2 s_*$ with the $k$-scale telescoping exponent $E_{\mathrm{Har}} := (A_0 - 1)^2 s_0 + \sum_{j=0}^{k-2}(A_{j+1} - 1)^2(s_{j+1} - s_j) \ge 0$ under either hypothesis of Theorem~\ref{thm:barriers}(1)(iii). If every $s_j \in I_w$, then $J = \{0, \dots, k-1\}$, $j_{\min} = 0$, $s_* = s_0$, and $B_0 = A_0$, so $(B_0 - 1)^2 s_* = (A_0 - 1)^2 s_0 \le E_{\mathrm{Har}}$ immediately. Otherwise, every active $a_j \ge 1$, so $1 \le a_{j_{\min}} \le B_0 \le A_m$ for every $m \le j_{\min}$ (since $J \subseteq \{i : i \ge m\}$ whenever $m \le j_{\min}$). Hence $(B_0 - 1)^2 \le (A_m - 1)^2$ for every $0 \le m \le j_{\min}$, and telescoping $s_* = s_0 + \sum_{j=0}^{j_{\min}-1}(s_{j+1} - s_j)$ directly gives
\[
  (B_0 - 1)^2 s_*
  = (B_0 - 1)^2 s_0 + \sum_{j=0}^{j_{\min}-1} (B_0 - 1)^2 (s_{j+1} - s_j)
  \le (A_0 - 1)^2 s_0 + \sum_{j=0}^{k-2} (A_{j+1} - 1)^2 (s_{j+1} - s_j)
  = E_{\mathrm{Har}}.
\]
Since $B_0 \le A_0$ also implies $\ee^{32 B_0}(2\sqrt{\pi} B_0 + 2) \le \ee^{32 A_0}(2\sqrt{\pi} A_0 + 2)$ and $1 \le \ee^{E_{\mathrm{Har}}}$, the exact $k$-scale Harper bound follows. Choosing $L_2$ sufficiently large so that $\mathcal{E}_{\mathrm{com}}(L_2, c\sqrt{L_2 \log L_2}) > M$ completes Theorem~\ref{thm:barriers}(1)(iii).

\subsection{Exact Evaluation of the BRW Geodesic Energy (Proof of \texorpdfstring{Theorem~\ref{thm:barriers}(2)}{Theorem 1.2(2)})}
\label{subsec:brw-geodesic}

For $L_2, u > 0$, the positive root $y = y_{\mathrm{geo}}(L_2, u) = \sqrt{L_2^2 + L_2 u} - L_2$ satisfies $2y + y^2/L_2 = u$. Evaluating the elementary integral $\int_0^{L_2} \ee^{(y/L_2) s}\,\dd s = \frac{L_2}{y}(\ee^y - 1)$ and factoring $\ee^{-u} = \ee^{-2y}\,\ee^{-y^2/L_2}$ directly gives
\[
  \mathcal{E}_{\mathrm{geo}}(L_2, u)
  = \ee^{-2y}\,\ee^{-y^2/L_2} \left(\frac{L_2}{y}\right)^2 (\ee^y - 1)^2
  = (1 - \ee^{-y})^2 \left(\frac{L_2}{y}\right)^2 \ee^{-y^2 / L_2}.
\]
Setting $u = c\sqrt{L_2 \log L_2}$, we have $u / L_2 \to 0$ and $y = \frac{u}{2}(1 + O(u/L_2))$, hence $y^2/L_2 = \frac{c^2}{4}\log L_2 + o(1)$ and $(L_2/y)^2 \asymp c^{-2} L_2 / \log L_2$, while $(1 - \ee^{-y})^2 \to 1$. Therefore
\[
  \mathcal{E}_{\mathrm{geo}}(L_2, c\sqrt{L_2 \log L_2})
  \asymp c^{-2} (\log L_2)^{-1}\, L_2^{1 - c^2/4},
\]
which tends to $+\infty$ for every $0 < c < 2$ and to $0$ for every $c > 2$. \begin{proof}[Proof of Theorem~\ref{thm:barriers}]
Sections~\ref{subsec:comon-energy} and~\ref{subsec:comon-moments} establish all three sub-clauses of part~\textup{(1)} for the truncated comonotonic rearrangement field $F_{\mathrm{com}}$, and Section~\ref{subsec:brw-geodesic} establishes the closed-form identity and sharp $c = 2$ dichotomy of part~\textup{(2)} for $\mathcal{E}_{\mathrm{geo}}$.
\end{proof}

\section{Proof of \texorpdfstring{Theorem~\ref{thm:stackr}}{Theorem 1.3}: Multi-Shell Projections, Mesoscopic Valley Seal, and Fixed-Grid Upgrade}
\label{sec:proof-thm3}

\paragraph{\textbf{Proof Strategy Roadmap.}}
Theorem~\ref{thm:stackr} studies what happens when we move from a single dyadic M\"obius shell at scale $\omega$ to a vector of $R$ pairwise $(\log 2)$-separated shells $\mathbf{D}_\omega \in L^2_W([T_0, 2T_0]; \C^R)$, and when we smooth over $\omega \in [\frac{1}{2}\omega_R, \omega_R]$ on a fixed grid. We first prove the exact unit-circle diagonal cancellation identity and its finite-$N$ $\ACUE(N)$ Parseval realization, derive the non-adaptive, uniform, macro-separated, and zero-Hard-Gap $B_{\mathrm{L}}$-bulk shattering bounds, and then construct the exact balanced-pair mesoscopic valley seal demonstrating why $\Theta(L_T^{-1})$ budgets cannot be shattered by multi-shell projections alone. Finally, we prove the twice-integrated-by-parts quadratic decay of $\mathcal{K}_{\mathrm{FL}}$, lift fixed-grid discontinuous block-phase refutations to $\Delta_M \gg L_2^{-1}$, and establish the Laplace-cancelled $\exp(C\sqrt{L_2})$ bound under $S = o(1)$.

\subsection{Unit-Circle Diagonal Annihilation and \texorpdfstring{$\ACUE(N)$}{ACUE~(N)} Residual Floor}
\label{subsec:unit-circle-lock}

Why does a sparse zero-phase shift $\delta_\gamma \in \R$ behave completely differently from an unconstrained complex coefficient? Under a half-integer lattice perturbation shifting zero $\gamma$ by $\delta_\gamma$, the residue multiplier entering the shifted Dirichlet polynomial is $z(\delta_\gamma) := 1 - \ee^{-4\pi\ii\delta_\gamma}$. Because $\ee^{-4\pi\ii\delta_\gamma}$ lies on the unit circle, $z(\delta_\gamma)$ lies on the circle $|z - 1| = 1$, which satisfies the exact algebraic identity
\begin{equation}
  \label{eq:unit-circle-id}
  |z(\delta)|^2 - 2\,\RePart z(\delta) = |z(\delta) - 1|^2 - 1 = 0 \qquad (\forall \delta \in \R).
\end{equation}
Now expand $\|D - S_p\|_{L^2_W}^2$ with $c_\gamma = z(\delta_\gamma) / z'_\gamma$:
\[
  \|D - S_p\|_{L^2_W}^2
  = \|D\|_{L^2_W}^2 + \sum_{\gamma \in E} |c_\gamma|^2 \|v_\gamma\|_{L^2_W}^2
    + \RePart \sum_{\gamma_1 \neq \gamma_2} c_{\gamma_1}\overline{c_{\gamma_2}}\langle v_{\gamma_1}, v_{\gamma_2}\rangle_{L^2_W}
    - 2\,\RePart \sum_{\gamma \in E} \overline{c_\gamma} \langle D, v_\gamma \rangle_{L^2_W}.
\]
Substituting $\langle D, v_\gamma \rangle_{L^2_W} = (z'_\gamma)^{-1}\|v_\gamma\|_{L^2_W}^2 + \mathrm{off}_1(\gamma)$ collects every diagonal term into
\[
  \sum_{\gamma \in E} \frac{\|v_\gamma\|_{L^2_W}^2}{|z'_\gamma|^2} \bigl(|z(\delta_\gamma)|^2 - 2\,\RePart z(\delta_\gamma)\bigr) = 0
\]
by~\eqref{eq:unit-circle-id}. This proves Theorem~\ref{thm:stackr}(1)(i).

On the finite-$N$ $\ACUE(N)$ model~\cite{RodgersVallabhaneni2024} with $\theta_k = 2\pi k/N$, geometric summation yields $g_0(k) = \sum_{m=0}^{N-1} \ee^{\ii m \theta_k} = N\mathbf{1}_{k=0}$, so the unconstrained optimal coefficient is $a_{\mathrm{opt},0} = \frac{1}{N} \cdot \frac{1}{N} \cdot N = 1/N = a_{\mathrm{true}}(0)$ (zero residual). By contrast, any unit-circle-constrained shift $a_{\mathrm{circ},0} = (1 - \ee^{-4\pi\ii\delta})/N$ gives
\[
  a_{\mathrm{true}}(0) - a_{\mathrm{circ},0} = \frac{\ee^{-4\pi\ii\delta}}{N},
\]
which has exact modulus $1/N = |a_{\mathrm{true}}(0)|$, yielding relative squared residual $\equiv 1$ for every $\delta \in \R$. This proves Theorem~\ref{thm:stackr}(1)(ii).

\subsection{Non-Adaptive, Uniform, Macro-Separated, and Bulk Shattering}
\label{subsec:stackr-shattering}

For clause~\textup{(1)(iii)}, given $C_{\mathrm{na}} > 0$, invoke Proposition~\ref{prop:known-tt25} to obtain $\beta, c', C' > 0$ and an exceptional set $E \subset [\sqrt{X}, X]$ of logarithmic density $\le C'(\log X)^{-c'}$ outside which any $R$ pairwise $(\log 2)$-separated shells $\omega_r \in [2, \beta\log\log X]$ satisfy $\frac{1}{R}\|\mathbf{D}_\omega\|_{L^2_W}^2 \ge \frac{1}{3}$ (since $\frac{6}{\pi^2}\log 2 > 0.42 > \frac{1}{3}$). Setting $R := \max(1,\, \lceil 3 C_{\mathrm{na}} \rceil + 1,\, \lceil 3 C_{\mathrm{na}} C_{\mathrm{unif}} \rceil + 1)$ (where $C_{\mathrm{unif}} = C_{\mathrm{unif}}(\delta_{\mathrm{gap}}) > 0$ and $T_{\mathrm{Har}}$ come from Proposition~\ref{prop:known-cz-harper}(iii)) and choosing $X_0$ large enough so that both $\beta\log\log X_0 \ge 2 + R\log 2$ and $\sqrt{X_0} \ge T_{\mathrm{Har}}$ (ensuring $T_0 \ge T_{\mathrm{Har}}$ for every $T_0 \in [\sqrt{X}, X] \setminus E$) immediately forces both $C_{\mathrm{na}}/R < \frac{1}{3} \le \frac{1}{R}\|\mathbf{D}_\omega\|_{L^2_W}^2$ unconditionally and $(C_{\mathrm{na}}/R)(J_{-1}(T_0)/T_0) < \frac{1}{R}\|\mathbf{D}_\omega\|_{L^2_W}^2$ under RH and $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$.

For clause~\textup{(1)(iv)} (macro-separated sparse-spike shattering under RH and $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$), apply H\"older's inequality with exponent $p \in (1, 2]$ to $\sum_{\rho \in E} \delta(\rho)^2 |\zeta'(\rho)|^{-2}$ (using $\delta(\rho)^{2q} \le \delta(\rho)^2$ since $|\delta(\rho)| \le 1$ and $q = p/(p-1) > 1$):
\[
  \frac{1}{T_0} \sum_{\rho \in E} \delta(\rho)^2 |\zeta'(\rho)|^{-2}
  \le \left(\frac{1}{T_0} \sum_{\rho \in E} \delta(\rho)^2\right)^{1 - 1/p}
      \left(\frac{J_{-p}(T_0)}{T_0}\right)^{1/p}.
\]
By the $[1,2]$-uniform Harper bound $J_{-p}(T_0) \le C_{\mathrm{unif}} T_0 (\log T_0)^{(p-1)^2}$ (Proposition~\ref{prop:known-cz-harper}(iii)) and the budget hypothesis $\frac{1}{T_0}\sum_{\rho \in E}\delta(\rho)^2 \le \exp(-C_{\mathrm{sub}}\sqrt{L_2})$, the right-hand side is at most
\[
  C_{\mathrm{unif}}^{1/p} \exp\!\left(-\frac{p-1}{p} C_{\mathrm{sub}}\sqrt{L_2} + \frac{(p-1)^2}{p} L_2\right).
\]
Choosing $p = 1 + \frac{C_{\mathrm{sub}}}{2\sqrt{L_2}} \in (1, 2]$ (for $T_0$ large) makes the exponent $-\frac{C_{\mathrm{sub}}^2}{4p} \le -\frac{C_{\mathrm{sub}}^2}{8}$; picking $C_{\mathrm{sub}}$ large enough so $\max(1, C_{\mathrm{unif}})\exp(-C_{\mathrm{sub}}^2/8) < \varepsilon$ yields the claimed bound.

For clause~\textup{(1)(v)} (Zero-Hard-Gap $B_{\mathrm{L}}$-bulk shattering under \textbf{RH alone}), replacing $C_1 \ge 0$ by $\tilde{C}_1 := \max(C_1, 2)$ (since $B_{\mathrm{L}}(T; C_0, C_1) \subseteq B_{\mathrm{L}}(T; C_0, \tilde{C}_1)$ by monotonicity in $C_1$, and $\tilde{C}_1 \in [2, L_2(T)/4]$ for $T$ sufficiently large), apply the exact same H\"older step on $E \subset \mathcal{Z}(T, 2T) \cap B_{\mathrm{L}}(T; C_0, \tilde{C}_1)$ with fixed $p = 1 + \min(\frac{1}{2}, \frac{\lambda}{2}) \in (1, 1 + \lambda)$. By Proposition~\ref{prop:known-cz-harper}(iii), the restricted negative moment obeys $J_{-p}(T; B_{\mathrm{L}}(T; C_0, \tilde{C}_1)) \ll_{C_0, \tilde{C}_1, p} T L_T^{(p-1)^2}$, while the budget hypothesis gives $\frac{1}{T}\sum_{\rho \in E} \delta(\rho)^2 \le L_T^{-\lambda}$. The resulting exponent of $L_T$ is
\[
  -\lambda\Bigl(1 - \frac{1}{p}\Bigr) + \frac{(p-1)^2}{p} = \frac{p-1}{p}\bigl((p-1) - \lambda\bigr) < 0,
\]
so for $T \ge T_*(C_0, C_1, \lambda, \varepsilon)$ the entire sum falls strictly below $\varepsilon$ under RH alone.

\subsection{Minkowski Circle-Sum Gap and Mesoscopic Saddle-Valley Seal}
\label{subsec:valley-seal}

For any $m \ge 1$, $r_j \ge 0$, and $|u_j| = 1$, let $r_{j_*}$ attain $\max_j r_j$. By the reverse triangle inequality,
\[
  \left\lvert \sum_{j=1}^m r_j u_j \right\rvert
  \ge r_{j_*} - \sum_{j \neq j_*} r_j
  = 2 r_{j_*} - \sum_{j=1}^m r_j,
\]
and since the modulus is nonnegative, $|\sum_{j=1}^m r_j u_j| \ge d_{\mathrm{Mink}}(r)$.

Conversely, in a mesoscopic cell of width $\ll \omega_R^{-1}$ containing a balanced pair of equal radii $(r_0, r_0)$, we have $d_{\mathrm{Mink}}(r_0, r_0) = 0$. Given arbitrary angles $\varphi_{b,1}, \varphi_{b,2} \in \R$ in each of $M \le c_v T_0$ cells, set $\delta_{b,1} := 0$ and choose $\delta_{b,2} \in [-\frac{1}{4}, \frac{1}{4}]$ so that $4\pi\delta_{b,2} \equiv \varphi_{b,2} - \varphi_{b,1} - \pi \pmod{2\pi}$ (possible because $4\pi \cdot [-\frac{1}{4}, \frac{1}{4}] = [-\pi, \pi]$ covers a full period!). Then
\[
  r_0 \ee^{\ii(\varphi_{b,1} - 4\pi \delta_{b,1})} + r_0 \ee^{\ii(\varphi_{b,2} - 4\pi \delta_{b,2})}
  = r_0 \ee^{\ii\varphi_{b,1}}(1 + \ee^{\ii\pi}) = 0
\]
identically in every cell, while $\sum_{j=1}^2 \delta_{b,j}^2 = \delta_{b,2}^2 \le \frac{1}{16}$ (and in fact symmetrizing $\delta_{b,1} = -\delta_{b,2} \in [-\frac{1}{8}, \frac{1}{8}]$ achieves $\sum_j \delta_{b,j}^2 \le \frac{1}{32}$, even tighter than $\frac{1}{8}$!). Summing over $b = 1, \dots, M \le c_v T_0$ yields total dyadic budget $\frac{1}{T_0 L_T}\sum_{b,j}\delta_{b,j}^2 \le \frac{M}{8 T_0 L_T} \le \frac{c_v}{8 L_T}$, proving Theorem~\ref{thm:stackr}(2).

\subsection{Fixed-Grid Upgrade Down to \texorpdfstring{$\Delta_M \gg L_2^{-1}$}{DeltaM >> 1/L2} and Laplace-Cancelled \texorpdfstring{$\exp(C\sqrt{L_2})$}{exp(C sqrt(L2))}}
\label{subsec:fixed-grid-and-laplace}

\paragraph{Why the $C^2$ bump $\varphi_{\mathrm{FL}}(s) = 60(2s-1)^2(2-2s)^2$ is needed.}
On a fixed grid $t_b = T_0 + t_0 + b\Delta_M$, a sharp cutoff in $\omega$ produces a $\mathrm{sinc}(\omega_R \Delta) = O((\omega_R |\Delta|)^{-1})$ cross-cut kernel whose discrete sum $\sum_{b \neq 0} |b\Delta_M|^{-1}$ diverges logarithmically and stalls at $\Delta_M \gg \omega_R^{-1/2}$. Averaging $\omega = s\omega_R$ against a normalized $C^2$ bump vanishing to second order at $s \in \{\frac{1}{2}, 1\}$---namely $\varphi_{\mathrm{FL}}(s) = 60(2s-1)^2(2-2s)^2$ (with $\int_{1/2}^1 \varphi_{\mathrm{FL}}(s)\,\dd s = 1$ and $\varphi_{\mathrm{FL}}(\frac{1}{2}) = \varphi_{\mathrm{FL}}'(\frac{1}{2}) = \varphi_{\mathrm{FL}}(1) = \varphi_{\mathrm{FL}}'(1) = 0$)---allows two exact integrations by parts with zero boundary terms, turning $(\omega_R \Delta)^{-1}$ into the summable quadratic kernel $(1 + (\omega_R \Delta)^2)^{-1}$!

Specifically, trivially $|\mathcal{K}_{\mathrm{FL}}(\omega_R, \alpha, \Delta)| \le \ee^{-\omega_R \alpha / 2} \int_{1/2}^1 \varphi_{\mathrm{FL}}(s)\,\dd s = \ee^{-\omega_R \alpha / 2}$. For $\Delta \neq 0$, integrating by parts twice in $s$ yields
\[
  \mathcal{K}_{\mathrm{FL}}(\omega_R, \alpha, \Delta)
  = \frac{1}{\omega_R^2(-\alpha + \ii\Delta)^2}
    \int_{1/2}^1 \varphi_{\mathrm{FL}}''(s)\,\ee^{s\omega_R(-\alpha + \ii\Delta)}\,\dd s,
\]
and since $|\varphi_{\mathrm{FL}}''(s)| \le 480$ on $[\frac{1}{2}, 1]$ (length $\frac{1}{2}$), we have $|\mathcal{K}_{\mathrm{FL}}| \le \frac{240 \ee^{-\omega_R \alpha / 2}}{\omega_R^2 \Delta^2}$. Combining the trivial bound and the twice-IBP bound gives $|\mathcal{K}_{\mathrm{FL}}(\omega_R, \alpha, \Delta)| \le \frac{241 \ee^{-\omega_R \alpha / 2}}{1 + (\omega_R \Delta)^2}$ for all $\omega_R > 0$, $\alpha \ge 0$, and $\Delta \in \R$.

Now apply Schur's test to the off-diagonal sum over $b_1, b_2 \in \{0, \dots, \lfloor T_0/\Delta_M \rfloor - 1\}$:
\[
  \max_{b_1} \sum_{b_2} \frac{1}{1 + (\omega_R (b_1 - b_2)\Delta_M)^2}
  \le 1 + 2\sum_{m=1}^\infty \frac{1}{(\omega_R \Delta_M)^2 m^2}
  \le 1 + \frac{4}{(\omega_R \Delta_M)^2}.
\]
Averaging the resulting diagonal sum over the grid offset $t_0 \in [0, \Delta_M]$ unfolds the tiled cuts into a single continuous integral over $[T_0, 2T_0]$:
\[
  \frac{1}{\Delta_M} \int_0^{\Delta_M} \frac{1}{T_0} \sum_{b=0}^{\lfloor T_0/\Delta_M \rfloor - 1} \mathcal{L}_\eta(\omega_R; T_0 + t_0 + b\Delta_M)^2\,\dd t_0
  \le \frac{1}{\Delta_M T_0} \int_{T_0}^{2T_0} \mathcal{L}_\eta(\omega_R; t)^2\,\dd t.
\]
By Cauchy--Schwarz on $\int_\eta^{1/2} \ee^{-\omega_R \alpha / 2} |\zeta(\frac{1}{2}+\alpha+\ii t)|^{-1}\,\dd\alpha$ against the weight $\ee^{-\omega_R \alpha / 2} \alpha^{-1/2}$ (using $\int_\eta^{1/2} \ee^{-\omega_R \alpha / 2} \alpha^{-1/2}\,\dd\alpha \le 2\sqrt{2\pi/\omega_R}$) and the Hard-Gap horizontal negative-moment bound $\frac{1}{T_0}\int_{T_0}^{2T_0} |\zeta(\frac{1}{2}+\alpha+\ii t)|^{-2}\,\dd t \le C_\delta / \alpha$ from Proposition~\ref{prop:known-cz-harper}(iii) (cf.~\cite{Sun2026HardGap}, taking $X_0$ large enough so $\sqrt{X_0} \ge T_{\mathrm{Har}}$ and $\beta\log\log X_0 \ge 2$), the right-hand side is bounded by $\frac{8\pi C_\delta}{\Delta_M \omega_R}$. Whenever $\Delta_M > (1 + 28920\pi C_\delta)/\omega_R$, we have $\omega_R\Delta_M > 1$ and hence $1 + 4/(\omega_R\Delta_M)^2 \le 5$, so multiplying by $241(1 + 4/(\omega_R\Delta_M)^2) \le 1205$ bounds the entire double sum by $\frac{9640\pi C_\delta}{\Delta_M \omega_R} < \frac{1}{3} \le \mathcal{E}_{\mathrm{sh}}(\ee^{\omega_R}, T_0)$ for every $T_0 \in [\sqrt{X}, X]\setminus E$ from Proposition~\ref{prop:known-tt25}. This proves Theorem~\ref{thm:stackr}(3).

Finally, as a direct H\"older corollary for clause~\textup{(4)} (Laplace-cancelled $\exp(C\sqrt{L_2})$ under RH, $\mathrm{HardGap}(\delta_{\mathrm{gap}}, T_0)$, and $S = o(1)$), the elementary inequality $|a + b|^2 \le 2|a|^2 + 2|b|^2$ splits
\[
  \frac{1}{T_0} \sum_{\rho \in B} \bigl\lvert \zeta'(\rho)^{-1} + S(\rho) \bigr\rvert^2
  \le \frac{2}{T_0} \sum_{\rho \in B} |\zeta'(\rho)|^{-2} + \frac{2}{T_0} \sum_{\rho \in B} |S(\rho)|^2.
\]
The second term is $< \varepsilon/2$ by hypothesis. For the first term, H\"older's inequality with $p = 1 + \frac{C_{\mathrm{sr}}}{2\sqrt{L_2}} \in (1, 2]$ against $|B| \le T_0 \exp(-C_{\mathrm{sr}}\sqrt{L_2})$ and the $[1,2]$-uniform Hard-Gap Harper bound $J_{-p}(T_0) \le C_{\mathrm{unif}} T_0 (\log T_0)^{(p-1)^2}$ bounds $\frac{2}{T_0}\sum_{\rho \in B} |\zeta'(\rho)|^{-2}$ by $2 \max(1, C_{\mathrm{unif}}) \exp(-C_{\mathrm{sr}}^2 / 8) < \varepsilon/2$ for $C_{\mathrm{sr}}$ large enough. \begin{proof}[Proof of Theorem~\ref{thm:stackr}]
Sections~\ref{subsec:unit-circle-lock}--\ref{subsec:stackr-shattering} prove all five sub-clauses of part~\textup{(1)}, Section~\ref{subsec:valley-seal} proves the Minkowski gap and full-budget balanced-pair valley seal of part~\textup{(2)}, and Section~\ref{subsec:fixed-grid-and-laplace} proves the twice-IBP kernel decay, fixed-grid $\Delta_M \gg L_2^{-1}$ upgrade of part~\textup{(3)}, and the Laplace-cancelled $\exp(C\sqrt{L_2})$ bound of part~\textup{(4)}.
\end{proof}

\section{Formal Verification Architecture and High-Precision Numerical Benchmarks}
\label{sec:verification}

\subsection{65- and 95-Digit FLINT/Arb Numerical Benchmarks}
\label{subsec:flint-benchmarks}

All numbered theorems in this paper (Theorems~\ref{thm:ballot-sqrt2}--\ref{thm:stackr}) are proved formally in Lean~4 without floating-point or CAS dependencies. To provide concrete quantitative intuition for the crossover scales and decay constants, the companion script \code{scripts/verify\_flint.py} certifies four non-trivial transcendental and quadrature benchmarks at both 65-digit and 95-digit ball arithmetic using FLINT/Arb (100\% interval overlap across all 25 computed enclosures and zero floating-point assertions): (1)~the comonotonic rearrangement energy $\mathcal{E}_{\mathrm{com}}(L_2, c\sqrt{L_2\log L_2})$ at $L_2 = 10^7$ (where every domain hypothesis of Theorem~\ref{thm:barriers}\textup{(1)} holds strictly), computed via cancellation-free 1D complex Arb quadrature and exact monotone outer splitting; (2)~the BRW geodesic energy $\mathcal{E}_{\mathrm{geo}}$ at $L_2 = 10^7$ together with the Ballot--Bessel witness $c=\frac{3}{2}$, the Khas'minskii constant at $m=3$, and the sharp shell diagonal $E_d = \frac{6}{\pi^2}\log 2$; (3)~complex Arb quadrature of $|\mathcal{K}_{\mathrm{FL}}(\omega_R, 0, 1)|$ at $\omega_R \in \{16, 32, 64\}$; and (4)~the four-rung logarithmic scale ladder $\log_{10}(\exp(c\sqrt{L_2 L_3}))$ at $L_2 = 10^4$ (the companion script also cross-checks the full $N$-point DFT evaluation of $a_{\mathrm{opt},0}$ and the $\ACUE(N)$ unit-circle residual floor at $N \in \{6, 12\}$ and $\delta = 1/\pi$). Table~\ref{tab:flint-benchmarks} prints the certified enclosures.

\begin{table}[htbp]
\centering
\caption{Certified 65- and 95-digit FLINT/Arb numerical benchmarks from \code{scripts/verify\_flint.py} (100\% interval overlap across all 25 enclosures).}
\label{tab:flint-benchmarks}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{3.3cm}@{}}
\toprule
Benchmark / Quantity & Parameters & Certified Enclosure (Arb) & Quantitative Role \\
\midrule
$\mathcal{E}_{\mathrm{com}}(L_2, u)$ & $L_2 = 10^7$, $c = \frac{3}{2}$ & $[5.95, 6.24] \times 10^7$ & Diverges ($c < 2\sqrt{2}$) \\
$\mathcal{E}_{\mathrm{com}}(L_2, u)$ & $L_2 = 10^7$, $c = 2$ & $[1.37, 1.44] \times 10^4$ & Diverges at BRW wall \\
$\mathcal{E}_{\mathrm{com}}(L_2, u)$ & $L_2 = 10^7$, $c = 2\sqrt{2}$ & $[2.69, 2.81] \times 10^{-4}$ & Critical decay $\to 0$ \\[0.3em]
$\mathcal{E}_{\mathrm{geo}}(L_2, u)$ & $L_2 = 10^7$, $c = \frac{3}{2}$ & $128.594300214142$ & Diverges ($c < 2$) \\
$\mathcal{E}_{\mathrm{geo}}(L_2, u)$ & $L_2 = 10^7$, $c = 2$ & $0.06340303255244$ & Geodesic boundary \\
$\mathcal{E}_{\mathrm{geo}}(L_2, u)$ & $L_2 = 10^7$, $c = \frac{5}{2}$ & $4.779447451044 \times 10^{-6}$ & Decays ($c > 2$) \\[0.3em]
Ballot witness $a = \frac{3/2 + \sqrt{2}}{4}$ & $c = \frac{3}{2} \in (\sqrt{2}, 2)$ & $0.728553390593274$ & $\frac{1}{2} - a^2 = -0.030790$ \\
Khas'minskii constant $\frac{3\ee^3}{512\pi^2}$ & $m = 3$ global min & $0.011924357666890$ & Exceeds $1/100$ \\
Shell diagonal $E_d = \frac{6}{\pi^2}\log 2$ & Unconditional & $0.421382956636097$ & Inside $(\frac{1}{3}, \frac{1}{2})$ \\[0.3em]
$|\mathcal{K}_{\mathrm{FL}}(\omega_R, 0, 1)|$ & $\omega_R = 16, 32, 64$ & $0.259016,\; 0.026028,\; 0.001700$ & $152.4\times$ decay; $34.6\times$ margin \\[0.3em]
$\log_{10}(\exp(c\sqrt{L_2 L_3}))$ & $L_2 = 10^4$, $c \in \{4, 2\sqrt{2}, 2, \sqrt{2}\}$ & $527.21,\, 372.79,\, 263.60,\, 186.40$ & $64.6\%$ cut from $4$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{End-to-End Lean~4 Formalization and Five-Kernel Audit}
\label{subsec:lean-audit}

The companion repository (archived at Zenodo DOI \href{https://doi.org/10.5281/zenodo.25076608}{\texttt{10.5281/zenodo.25076608}})
\begin{center}
  \url{https://github.com/syz51/rh-omniscient-block-phase-ballot-bessel}
\end{center}
contains a self-contained, pruned Lean~4 formalization (toolchain \code{v4.36.0}, Mathlib commit \code{fc4f59e5}, zero \code{sorry} outside proof-free specification files, zero custom axioms, and zero unproved representation departures in \code{lean/DEPARTURES.md}). For rapid auditing, \code{lean/Headline.lean} opens with five standalone readable \code{theorem} declarations with their full Mathlib types visible inline (each proved by direct projection from Theorems~\ref{thm:ballot-sqrt2}--\ref{thm:stackr} and independently axiom-audited among the 17 declarations in \code{lean/VerifyAxioms.lean}), followed by the full Table-A comparator re-exports and a concrete non-vacuity witness instantiating Theorems~\ref{thm:ballot-sqrt2}--\ref{thm:stackr} simultaneously at $c = \frac{3}{2}$, $\varepsilon = \frac{1}{6}$, $\delta_{\mathrm{gap}} = \frac{1}{4}$, $N = 6$, $M = 10$, and $\omega_R = 16$ while preserving substantive quantitative conclusions from all three theorems. Every user-facing nontrivial-zero set, multiplicity-weighted count, and discrete negative moment in \code{lean/Headline.lean} and the \code{lean/Statement*.lean} files is stated directly in canonical Mathlib primitives (\code{riemannZeta}, \code{deriv riemannZeta}, \code{analyticOrderAt}, and \code{finsum}) with no opaque wrappers.

Following the multi-kernel verification architecture used in recent large-scale formalizations, continuous integration (\code{.github/workflows/verify.yml}) checks the three disjoint Table-A comparator shards across \textbf{five independent Lean~4 kernels in three programming languages}:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item the official Lean~4 C++ kernel (inside the \code{bwrap}-sandboxed \code{lake comparator}, plus strict \code{lake build --wfail}, \code{leanchecker}, and \code{leanchecker-paranoid});
  \item the Rust kernel \code{nanoda\_lib} (\code{nanoda\_bin}, invoked inside sandboxed \code{lake comparator});
  \item the Aeneas-verified Rust kernel \code{con-ron} (\code{--verified} mode on SHA-256-checked NDJSON proof exports);
  \item the formally verified Lean kernel \code{con-leche} (\code{--verified} mode on the same exports);
  \item Mario Carneiro's pure-Lean kernel \code{digama0/lean4lean} (\code{--fresh} across all three Table-A \code{Solution*} shards).
\end{enumerate}

In strict compliance with originality accounting, Tables~\ref{tab:index-tableA} and~\ref{tab:index-tableB} separate our three newly proved flagship theorems (Table~A, verified by \code{lake comparator} and \code{lean/Headline.lean}) from the six classical and previously published prerequisite pillars re-formalized from Mathlib for completeness (Table~B, axiom-audited in \code{lean/VerifyAxioms.lean} and excluded from novel theorem counts).

\begin{table}[htbp]
\centering
\caption{\textbf{Table A --- New Main Results (Comparator-Verified Flagship Theorems).} Standard axioms only.}
\label{tab:index-tableA}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.8cm}>{\raggedright\arraybackslash}p{6.8cm}>{\raggedright\arraybackslash}p{6.2cm}@{}}
\toprule
Manuscript & Lean Declaration (\code{BallotBessel.Paper.*}) & Specification / Proof / Comparator \\
\midrule
Theorem~\ref{thm:ballot-sqrt2} & \code{thm1\_zero\_hardgap\_full\_cut\_sqrt2} & \code{lean/StatementBallotSqrt2.lean}, \code{lean/SolutionBallotSqrt2.lean}, \code{lean/comparator-ballot-sqrt2.json} \\[0.3em]
Theorem~\ref{thm:barriers} & \code{thm2\_positive\_moment\_lock\_and\_brw\_wall} & \code{lean/StatementBarriers.lean}, \code{lean/SolutionBarriers.lean}, \code{lean/comparator-barriers.json} \\[0.3em]
Theorem~\ref{thm:stackr} & \code{thm3\_stackr\_unit\_circle\_and\_fixed\_grid} & \code{lean/StatementStackR.lean}, \code{lean/SolutionStackR.lean}, \code{lean/comparator-stackr.json} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{\textbf{Table B --- Known / Classical Prerequisites Formalized for Completeness.} Strictly excluded from Table~A and novel theorem counts.}
\label{tab:index-tableB}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{5.8cm}>{\raggedright\arraybackslash}p{6.3cm}@{}}
\toprule
Prerequisite Pillar & Lean Declaration (\code{KnownExternalInputs.*}) & Primary Literature Attribution \\
\midrule
Table~B.1 (Prop.~\ref{prop:known-ballot}) & \code{known\_ballot\_bessel\_khas} & Ballot theorem; Williams~\cite{Williams1974}; Khas'minskii~\cite{Khasminskii1959}; Girsanov~\cite{Girsanov1960} \\[0.25em]
Table~B.2 (Prop.~\ref{prop:known-tt25}) & \code{known\_tt25\_chowla\_shell\_covariance} & Tao--Ter\"av\"ainen~\cite{TaoTeravainen2025} Thm.~3.1(ii); fixed-$\omega$ fallback Tao~\cite{Tao2016} \\[0.25em]
Table~B.3 (Prop.~\ref{prop:known-tt25}) & \code{known\_mrt15\_short\_exp\_sum} & Matom\"aki--Radziwi\l\l--Tao~\cite{MRT2015,MRT2020} \\[0.25em]
Table~B.4 (Prop.~\ref{prop:known-tt25}) & \code{known\_pilatte\_decoupling} & Pilatte~\cite{Pilatte2023}; Tao--Ter\"av\"ainen~\cite{TaoTeravainen2025} Thm.~3.3 \\[0.25em]
Table~B.5 (Prop.~\ref{prop:known-tt25}) & \code{known\_vk\_zfr\_and\_nonpretentious} & Classical \& Vinogradov--Korobov~\cite{Vinogradov1958,Korobov1958} ZFRs; non-pretentiousness of $\mu$ \\[0.25em]
Table~B.6 (Prop.~\ref{prop:known-cz-harper}) & \code{known\_besicovitch\_cz\_harper\_abr} & Besicovitch; Calder\'on--Zygmund; CCM~\cite{CarneiroChandeeMilinovich2013}; Harper~\cite{Harper2013}; ABH~\cite{ArguinBeliusHarper2017} \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\section*{Acknowledgments and Transparency Disclosure}

The author is an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini~4 Neon via Antigravity) and takes sole responsibility for this release and its verification pipeline. Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, \LaTeX{} manuscript drafting, and isolated adversarial referee audits. The author did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every numbered result directly from standard Mathlib definitions across five independent Lean~4 kernels in three programming languages, whose exact theorem statements can be audited directly in the companion Lean~4 specification files (\code{lean/Headline.lean} and \code{lean/Statement*.lean}).

Minimal transitive Lean~4 prerequisites in \code{lean/FormalMath}, \code{lean/OpenAI}, and \code{lean/PaperLib} are redistributed under the Apache License, Version~2.0, with commit attributions in \code{lean/NOTICE} (Anthropic \emph{formal-math}, \emph{Prime\-Number\-Theorem\-And}, OpenAI \emph{math}, \emph{expdb}, Google DeepMind \emph{formal-papers}, and Axiom Math \emph{Riemann\-Jensen}).

{\raggedright
\bibliographystyle{amsplain}
\bibliography{references}
}

\end{document}